\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathpazo}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=28mm,right=28mm,top=24mm,bottom=24mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Chill's problem on noncommutative Lp-spaces},
 pdflang={en}, pdfauthor={Daniel Kmita and Carlos Lizama},
 pdfsubject={Spectral and growth bounds for individually eventually positive semigroups},
 pdfkeywords={eventual positivity, growth bound, spectral bound, noncommutative Lp-spaces}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\N}{\mathcal N}
\newcommand{\M}{\mathcal M}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf{1}}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\B}{\mathcal B}
\newcommand{\LP}{\mathsf L}
\newcommand{\eps}{\varepsilon}
\newcommand{\HF}{\mathcal R}
\newcommand{\A}{\mathcal A}
\newcommand{\sa}{\mathrm{sa}}
\newcommand{\etr}{\operatorname{tr}}
\newcommand{\Ex}{\mathcal E}
\newcommand{\ii}{\mathrm i}
\newcommand{\pc}{\mathcal P}
\newcommand{\dvol}{\mathfrak d}
\newcommand{\arxid}[2]{\href{https://arxiv.org/abs/#1}{arXiv:#1}. \doi{10.48550/arXiv.#2}}
\DeclareMathOperator{\Rea}{Re}
\newcommand{\doi}[1]{\url{https://doi.org/#1}}
\begin{document}

\begin{center}
{\LARGE\bfseries Chill's problem on noncommutative \(L^p\)-spaces\par}
\vspace{7pt}
{\large Daniel Kmita\textsuperscript{a} and Carlos Lizama\textsuperscript{b}\par}
\vspace{5pt}
{\small
\textsuperscript{a}\,Departamento de Matem\'atica, Universidade Federal de Santa Catarina\\
Campus Trindade, 88040-900 Florian\'opolis, SC, Brazil\\
\href{mailto:danieljkm77@gmail.com}{danieljkm77@gmail.com}\\[3pt]
\textsuperscript{b}\,Departamento de Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de Chile\\
Las Sophoras 165, Estaci\'on Central, Santiago, Chile\\
Corresponding author\enspace\href{mailto:carlos.lizama@usach.cl}{carlos.lizama@usach.cl}\par}
\end{center}

\begin{abstract}
We prove that individual eventual positivity forces equality of the spectral and growth bounds on all semifinite tracial \(L^p\)-spaces precisely for \(p=1\) or \(2\le p<\infty\). This answers a question of Ralph Chill. The same classification holds on the hyperfinite factor of type \(\mathrm{II}_1\) alone. For each \(1<p<2\) we construct an individually eventually positive semigroup \(T\) on this factor. Its generator has spectrum \(\{0\}\) and satisfies the Kreiss resolvent condition. For every \(t>0\), \(T(t)\) fails to be positive. Yet one orbit stays positive and grows exponentially in \(L^p\) while converging in \(L^1\). We show that a convolution estimate for operator-valued kernels with a one-sided order bound holds exactly when the spectral equality is universal. In that range a resolvent bound on the positive real axis yields an explicit sublinear growth estimate.
\end{abstract}

{\small\raggedright
\par}

\section{Introduction}

Can a semigroup grow exponentially if its generator has spectrum \(\{0\}\) and every positive initial vector gives rise to an orbit that eventually becomes positive? On classical \(L^p\)-spaces this is impossible for any \(1\le p<\infty\). We show that on the \(L^p\)-spaces of a single finite von Neumann algebra it is possible precisely when \(1<p<2\).

Let \((\M,\tau)\) be a von Neumann algebra with a normal faithful semifinite trace, and let \(T=(T(t))_{t\ge0}\) be a \(C_0\)-semigroup on \(L^p(\M,\tau)\), where \(1\le p<\infty\). The spectral bound of its generator \(A\) and the growth bound of \(T\) are
\[
 s(A)=\sup_{\lambda\in\sigma(A)}\Rea\lambda,\qquad
 \omega_0(T)=\inf\{\omega\in\R:\sup_{t\ge0}e^{-\omega t}\|T(t)\|<\infty\},
\]
with \(\sup\varnothing=-\infty\). One always has \(s(A)\le\omega_0(T)\).

We call \(T\) \emph{individually eventually positive} if for each \(x\ge0\) there is a time \(t_x\ge0\) such that \(T(t)x\ge0\) for all \(t\ge t_x\). If a common time works for every \(x\ge0\), we call \(T\) \emph{uniformly eventually positive}. Ralph Chill asked whether individual eventual positivity forces \(s(A)=\omega_0(T)\). Sahiba Arora communicated his question as Problem~19 in \cite{opso}.

Write \(\HF\) for the hyperfinite factor of type \(\mathrm{II}_1\) with its normalized trace. We use its realization as an infinite tensor product of \(2\times2\) matrix algebras.

\begin{theorem}\label{th:main}
For \(1\le p<\infty\) the following assertions are equivalent.
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\item[\rm (i)] \(s(A)=\omega_0(T)\) for every individually eventually positive \(C_0\)-semigroup on every \(L^p(\M,\tau)\) as above.
\item[\rm (ii)] The same equality holds for every individually eventually positive \(C_0\)-semigroup on \(L^p(\HF)\).
\item[\rm (iii)] \(p=1\) or \(2\le p<\infty\).
\end{enumerate}
\end{theorem}

At \(p=1\) the norm is additive on positive elements, since it is given there by the trace. For \(p>1\) classical arguments can use pointwise suprema. Two noncommuting positive operators need not even have a least upper bound. At \(p=2\) Plancherel's theorem provides an alternative. Above two we recover a Hilbert space estimate by introducing suitable weights. The counterexamples for \(1<p<2\) show that the obstruction in this range persists even when the algebra and trace are fixed.

\subsection{Exponential growth on a fixed factor}
For each \(1<p<2\) we construct an individually eventually positive semigroup \(T\) on \(L^p(\HF)\) which fixes the identity \(\one\) and preserves the trace. Each \(T(t)\) is \emph{real}, meaning that it maps self-adjoint elements to self-adjoint elements. The semigroup may depend on \(p\), but its exponential growth rate is the same throughout this interval. More precisely,
\begin{equation}\label{eq:gap}
 \sigma(A)=\{0\},\qquad e^{\gamma t}\le\|T(t)\|\le C_p e^{\gamma t},\qquad
 2\int_0^1 e^{-\gamma s}\,ds=1,\quad \gamma>0 .
\end{equation}
Zero is a simple pole of the resolvent with spectral projection \(Pf=\tau(f)\one\). For each \(0\ne f\ge0\) we have \(T(t)f\ge\tfrac12\tau(f)\one\) for all sufficiently large \(t\). Yet for every \(t>0\) the operator \(T(t)\) fails to be positive.

A single orbit exhibits the full exponential rate. There is an \(f\) with \(\tau(f)=1\) such that \(T(t)f\ge\one/2\) for every \(t\ge0\) and
\[
 \lim_{t\to\infty}\|T(t)f-\one\|_1=0,\qquad
 \lim_{t\to\infty}t^{-1}\log\|T(t)f\|_p=\gamma .
\]
Thus the same positive orbit converges to \(Pf\) in \(L^1\) and grows exponentially in \(L^p\). Shifting \(A\) by \(-\gamma/2\) gives a negative spectral bound and a positive growth bound while retaining individual eventual positivity.

The dependence of the time \(t_x\) on \(x\) is essential. A common time gives equality of the bounds for every finite \(p\). Indeed, for \(1<p<2\), positivity of \(T(t)\) for all large \(t\) passes to the adjoint semigroup on the dual space with exponent \(q=p/(p-1)>2\). For individual times, testing \(T(t)'y\) against a positive vector \(x\) only gives a time that may depend on \(x\).

\subsection{Resolvent bounds and growth}
Write \(R(\lambda,A)=(\lambda-A)^{-1}\) for \(\lambda\) in the resolvent set \(\rho(A)\). We call \(T\) \emph{Abel bounded} with constant \(K\ge1\) if
\[
 (0,\infty)\subset\rho(A),\qquad \lambda\|R(\lambda,A)\|\le K\quad(\lambda>0).
\]
The \emph{Kreiss condition} requires the open right half-plane to lie in \(\rho(A)\) and
\((\Rea\lambda)\|R(\lambda,A)\|\le K\) throughout that half-plane. In particular the same \(K\) is an Abel bound.

\begin{theorem}\label{th:kreiss}
Let \(1\le p<\infty\) and let \(T\) be an individually eventually positive \(C_0\)-semigroup on \(L^p(\M,\tau)\).
For \(p\in\{1\}\cup[2,\infty)\), if \(T\) is Abel bounded with constant \(K\), then
\begin{equation}\label{eq:poly}
 \|T(t)\|=O_T(t^{1-\delta})\quad(t\to\infty),\qquad
 \delta=\frac{1}{p}\log_2\!\left(1+(4K)^{-p}\right).
\end{equation}
For every \(1<p<2\) there is an individually eventually positive \(C_0\)-semigroup on \(L^p(\HF)\) satisfying both the Kreiss condition and \eqref{eq:gap}.
\end{theorem}

The exponent in \eqref{eq:poly} depends only on \(p\) and \(K\). The implicit constant may depend on \(T\). We make no claim of optimality. On classical \(L^p\)-spaces the estimate extends to \(1<p<2\) under the same Abel bound.

\subsection{The order structure and the spectral bound}
On classical \(L^p\)-spaces, Weis \cite{weis,weis2} proved \(s(A)=\omega_0(T)\) for positive semigroups. For \(1<p<\infty\), Vogt \cite[Theorem~2]{vogt} proved the equality under uniform eventual positivity and Arnold \cite{arnold} under individual eventual positivity. Daners, Gl\"uck and Kennedy \cite[Theorem~7.8]{dgk} had already established the individual result on \(L^1\) and on Hilbert lattices. Arora and Gl\"uck \cite[Theorem~4]{ag} proved it on every AM-space, that is, a Banach lattice satisfying \(\|x\vee y\|=\max\{\|x\|,\|y\|\}\) for \(x,y\ge0\). Their argument takes the supremum, in the lattice order, of an entire compact segment of an orbit.

In the noncommutative setting, Arora, Chill and Srivastava \cite{acs} characterized domination of one real semigroup by another on the standard form of a von Neumann algebra. Their criterion uses the closed symmetric forms associated with the two semigroups. Such domination compares two evolutions at every time. In Chill's question the order information concerns a single evolution, and even the time from which it is available varies with the initial vector.

In the tracial setting, Prajapati, Sinha and Srivastava \cite[Theorems~3.1 and~3.2]{pss} treated positive semigroups on \(L^1\) and positive symmetric semigroups on \(L^2\), among other cases. The comment on Problem~19 in \cite{opso} points out that the proofs in \cite[Theorem~6.2.6]{gluck} and \cite[Theorem~7.8(i),(ii)]{dgk} adapt to individual eventual positivity at \(p=1,2\). We give direct proofs for these two exponents. Coine, Laforge and Ricard \cite[Theorem~3.11]{clr} proved the equality for positive semigroups on every semifinite tracial \(L^p\)-space, \(1\le p<\infty\). Their convolution estimate for positive kernels \cite[Corollary~2.8]{clr} also applies on compact intervals in a positive tail, by approximating the interval indicator in \(L^1\) with continuous cutoffs supported in that tail.

The quantitative question has a parallel history. Arnold and Coine \cite{ac} compared Abel and Kreiss boundedness on Banach lattices and proved a polynomial gap below linear growth for individually eventually positive, Kreiss bounded semigroups on AL-spaces, where the norm is additive on positive vectors. See Proposition~2.6 and Theorems~3.1 and~4.1 of their preprint. For \(1<p<\infty\), Arnold \cite{arnoldgap} obtained such a gap under individual eventual positivity and the Kreiss condition on classical \(L^p\)-spaces. Coine, Laforge and Ricard \cite[Theorem~3.9]{clr} obtained it for positive Kreiss bounded semigroups on noncommutative \(L^p\)-spaces. We apply their interval comparison to a single orbit after it has become positive. This gives the explicit exponent in \eqref{eq:poly} under the Abel bound.

\subsection{A convolution estimate and the construction of the examples}\label{sec:methods}
The same set of exponents as in Theorem~\ref{th:main} arises in a problem about operator-valued kernels that involves no semigroup. To explain the connection, put \(E=L^p(\M,\tau)\). Baire's theorem gives a vector \(x_0\ge0\), a constant \(c>0\) and a time \(t_0\) such that
\[
 T(t)z\ge-c\|z\|_pT(t)x_0\qquad(z\ge0,\ t\ge t_0).
\]
Thus a single positive orbit controls the error in the order inequality simultaneously for all positive inputs.

Consider a strongly continuous family of real contractions \(K_r\) on \(E\), \(-1\le r\le1\). Suppose that \(K_rz\ge-\|z\|_pD_r\) for \(z\ge0\), with \(D_r\ge0\) integrable. How small is the convolution operator
\[
 (\mathcal Kf)(t)=\int_0^1 K_{t-s} f(s)\,ds
 \quad\text{on }L^p(0,1;E)
\]
when both \(\|\int_{-1}^1 K_r\,dr\|\) and \(\|\int_{-1}^1 D_r\,dr\|_p\) are small? For \(p=1\) or \(p\ge2\) its norm tends to zero at a power rate, uniformly over all algebras and traces. For \(1<p<2\) it can stay bounded away from zero even on \(E=L^p(\HF)\) with \(D_r\) independent of \(r\).

The link with growth is particularly simple. In Section~\ref{sec:reduction} we apply the convolution estimate to normalized translates of \(T\). For \(0\le s,v\le1\) and \(b\ge2\),
\[
 T(b-1+v-s)T(s)x=T(b-1+v)x .
\]
The integrand is independent of \(s\). Applying \(T(1-v)\) after integration recovers \(T(b)x\). This reduces the growth problem to bounding the norms of integrals of \(T\) over intervals of length two. If \([a,\infty)\subset\rho(A)\), the resolvent \(R(a,A)\) preserves the cone of vectors whose entire forward orbits are positive. This controls the integrals for both Theorems~\ref{th:main} and~\ref{th:kreiss}.

In Section~\ref{sec:above} we prove the convolution estimate for \(p>2\). We split the input and the dual test function into spectral bands. A weighted Hilbert space estimate gives decay in one direction of the difference of band indices. For the other direction, polar decomposition allows us to recover the mixed terms as Fourier coefficients of a nonnegative trigonometric polynomial.

Section~\ref{sec:below} explains why averaging can conceal exponential growth for \(1<p<2\). We construct biorthogonal families of free random variables and replace them by matrices while preserving biorthogonality exactly. We then use the matrices to transfer data along finite chains of transport equations. At each transfer a cyclic shift depends on position. Averaging these shifts spreads a coordinate over \(N\) indices and produces the small factor \(N^{1/2-1/p}\) in the resolvent estimate. For a suitably chosen input, the initial index cancels the dependence on the intermediate positions up to a rounding error. After \(k\) transfers at most \(k+1\) indices occur at a given time and position. This gives the growing orbit. A rank-one projection ensures individual eventual positivity.

In Section~\ref{sec:factor} we embed the resulting finite type~I algebra in \(\HF\). To extend the semigroup to all of \(L^p(\HF)\), we construct a nilpotent translation semigroup on the kernel of the trace-preserving conditional expectation. Its generator has empty spectrum. A single transfer in the embedded algebra already proves the failure of the convolution estimate on \(L^p(\HF)\). Section~\ref{sec:class} completes the classification and explains how a pointwise supremum recovers the growth estimate for classical \(L^p\)-spaces when \(1<p<2\).

\paragraph{Notation.}
We follow \cite{px} for tracial \(L^p\)-spaces. Write \(E=L^p(\M,\tau)\) and \(E'=L^q(\M,\tau)\), where \(1/p+1/q=1\) and \(L^\infty(\M,\tau)=\M\). The pairing is bilinear, given by \(\tau(xy)\). The notation \(\|\cdot\|_r\) denotes the spatial norm, and \(\|\cdot\|_{r\to s}\) denotes the operator norm from \(L^r\) to \(L^s\). On \(I=[0,1]\) we write
\[
 \LP^r=L^r(I;L^r(\M,\tau)),\qquad
 \|f\|_{\infty,p}=\operatorname*{ess\,sup}_{s\in I}\|f(s)\|_p .
\]
We integrate operators in the strong operator topology. Constants denoted by \(C_p\) or implicit in \(\lesssim\) depend only on \(p\) and may change from line to line.

\newpage
\section{From eventual positivity to convolution on a fixed interval}\label{sec:reduction}

Let \(K:[-1,1]\to\mathcal L(E)\) be strongly continuous. Define
\[
       (\mathcal K f)(t)=\int_0^1 K_{t-s} f(s)\,ds,\qquad 0\le t\le1 .
\]
The following estimate is the main ingredient in the affirmative part of Theorem~\ref{th:main}.

\begin{theorem}\label{th:conv}
Let \(p=1\) or \(2\le p<\infty\). Suppose that each \(K_r\) is real, \(\sup_r\|K_r\|\le1\), and there exists \(D\in L^1([-1,1];E_+)\) such that, for almost every \(r\) and all \(z\in E_+\),
\begin{equation}\label{eq:ass}
 K_r z\ge-\|z\|_p D_r,\qquad
 \left\|\int_{-1}^1 K_r\,dr\right\|+
 \left\|\int_{-1}^1 D_r\,dr\right\|_p\le\varepsilon,\qquad 0<\varepsilon\le1 .
\end{equation}
Then
\begin{equation}\label{eq:conclusion}
 \|\mathcal K f\|_{\LP^p}
 \le C_p\varepsilon^{\alpha_p}\|f\|_{\LP^p},\qquad
 \alpha_p=\begin{cases}1,&p=1,2,\\[2pt]
                   \dfrac{p-2}{2(p-1)},&2<p<\infty .
          \end{cases}
\end{equation}
The constant is independent of the algebra, the trace and the kernel.
\end{theorem}

Only the norm of the integral of the error enters \eqref{eq:ass}. For semigroups this allows us to estimate both terms in \eqref{eq:ass} by a single operator integral.

\begin{proof}[Proof of Theorem~\ref{th:conv} for \(p=1,2\)]
Write \(V=\int_{-1}^1 K_r\,dr\) and \(D_*=\int_{-1}^1D_r\,dr\). For \(p=1\) and \(z\ge0\), positivity of \(K_rz+\|z\|_1D_r\) gives
\[
 \int_{-1}^1\|K_rz\|_1\,dr
 \le \tau(Vz)+2\|z\|_1\tau(D_*)\le2\varepsilon\|z\|_1 .
\]
Every \(z\) is a linear combination of four positive parts, each of norm at most \(\|z\|_1\). Hence Fubini's theorem gives
\[
 \int_I\|(\mathcal K f)(t)\|_1\,dt
 \le\int_I\!\int_{-1}^1\|K_r f(s)\|_1\,dr\,ds
 \le8\varepsilon\|f\|_{\LP^1}.
\]

For \(p=2\) and \(z,y\ge0\), the scalar function \(h(r)=\tau((K_rz)y)\) is real and \(h_-(r)\le\|z\|_2\tau(D_ry)\). Thus
\[
 \int_{-1}^1 |h(r)|\,dr
 \le\tau((Vz)y)+2\|z\|_2\tau(D_*y)
 \le2\varepsilon\|z\|_2\|y\|_2 .
\]
Decomposing both arguments into positive parts gives
\(\sup_{\xi\in\R}\|\int_{-1}^1e^{-\mathrm i\xi r}K_r\,dr\|\le32\varepsilon\).
Extend \(K\) and \(f\) by zero to the line. The Fourier transform of their convolution is the product of the operator multiplier and \(\widehat f\), by Fubini's theorem. Hilbert space Plancherel and restriction to \(I\) prove the estimate.
\end{proof}

Section~\ref{sec:above} contains the proof for \(p>2\). We first derive a bound that will also be used in Section~\ref{sec:class}.

\begin{proposition}\label{pr:reduction}
Let \(p=1\) or \(2\le p<\infty\). For every individually eventually positive \(C_0\)-semigroup \(S\) on \(E\) there exists \(C_S<\infty\) such that for \(t\ge2\),
\begin{equation}\label{eq:local}
 \sup_{0\le u\le t}\|S(u)\|\le C_S\left(1+
 \sup_{2\le u\le t}\left\|\int_{u-2}^u S(r)\,dr\right\|\right).
\end{equation}
\end{proposition}
\begin{proof}
We may assume that \(E\ne\{0\}\). The closed sets
\[
 F_m=\{x\ge0:S(t)x\ge0\ \text{for every }t\ge m\},
 \qquad m=1,2,\ldots,
\]
cover the complete metric space \(E_+\). By Baire's theorem some \(F_m\) contains the intersection of \(E_+\) with an open ball of radius \(2a_0>0\) centered at \(x_0\in E_+\). For each positive unit vector \(z\), both \(x_0\) and \(x_0+a_0 z\) belong to \(F_m\). Consequently \(S(t)\) is real for \(t\ge m\) and
\begin{equation}\label{eq:baire}
     S(t)z\ge-a_0^{-1}\|z\|_p S(t)x_0
               \qquad(z\in E_+,\ t\ge m).
\end{equation}
Fix \(t\ge2\), write \(M=\sup_{0\le u\le t}\|S(u)\|\), and choose \(b\in[0,t]\) with \(\|S(b)\|\ge M/2\). If \(b<m+2\), local boundedness gives the conclusion. Otherwise set
\[
 K_r=M^{-1}S(b-1+r),\qquad D_r=a_0^{-1}K_r x_0,\qquad -1\le r\le1.
\]
These are real contractions \(K_r\) and positive vectors \(D_r\) satisfying the order inequality in \eqref{eq:ass}. Moreover,
\[
 \left\|\int_{-1}^1 K_r\,dr\right\|+\left\|\int_{-1}^1D_r\,dr\right\|_p
 \le \frac{1+a_0^{-1}\|x_0\|_p}{M}\left\|\int_{b-2}^bS(r)\,dr\right\|=:\eta.
\]
Choose a unit vector \(z\) with \(\|S(b)z\|_p\ge M/4\). For \(f(s)=S(s)z\) we have \(\|f\|_{\LP^p}\le L:=\sup_{0\le s\le1}\|S(s)\|\) and
\[
  (\mathcal Kf)(v)=M^{-1}S(b-1+v)z,\qquad
  \|(\mathcal Kf)(v)\|_p\ge1/(4L),\qquad 0\le v\le1,
\]
since \(S(1-v)(\mathcal Kf)(v)=M^{-1}S(b)z\). Hence \(\|\mathcal K\|\ge1/(4L^2)\). If \(\eta=0\), Theorem~\ref{th:conv} with \(\varepsilon\downarrow0\) contradicts this lower bound. For \(0<\eta\le1\) the theorem gives \(C_p\eta^{\alpha_p}\ge1/(4L^2)\). For \(\eta>1\) no estimate is needed. In all cases \(\eta\ge\min\{1,(4C_p L^2)^{-1/\alpha_p}\}>0\). This proves \eqref{eq:local}.
\end{proof}

\subsection{Real resolvents on positive orbits}
For a \(C_0\)-semigroup \(S\) on \(E\) define
\[
 \pc_S=\{w\in E:S(t)w\ge0\text{ for every }t\ge0\}.
\]
This closed convex cone is invariant under \(S\). The next observation applies even if \(S\) has no positivity property on the whole positive cone.

\begin{lemma}\label{lem:cone}
Let \(G\) generate \(S\) and suppose that \([c,\infty)\subset\rho(G)\) for some real \(c\). Then \(R(c,G)\pc_S\subset\pc_S\), and for \(w\in\pc_S\) and \(b>0\),
\begin{equation}\label{eq:ordres}
 0\le\int_0^b e^{-cs}S(s)w\,ds
 =R(c,G)w-e^{-cb}S(b)R(c,G)w\le R(c,G)w .
\end{equation}
\end{lemma}
\begin{proof}
Assume \(E\ne\{0\}\). Choose \(a>\max\{c,\omega_0(S)\}\). The Laplace integral at \(a\) preserves \(\pc_S\), since \(S(s)w\in\pc_S\) for every \(s\ge0\). Set \(M=\sup_{c\le r\le a}\|R(r,G)\|<\infty\). If \(r\in[c,a]\), \(0\le h<1/M\) and \(r-h\ge c\), then
\[
 R(r-h,G)=\sum_{k=0}^\infty h^k R(r,G)^{k+1}
\]
in operator norm. If \(R(r,G)\) preserves \(\pc_S\), so does every partial sum and hence the limit. Descending from \(a\) to \(c\) along a finite partition of mesh less than \(1/M\) proves invariance. The identity in \eqref{eq:ordres} follows by differentiating \(e^{-cs}S(s)R(c,G)w\), since \(R(c,G)w\in D(G)\). The integrand and the subtracted term are positive.
\end{proof}

\begin{corollary}\label{cor:above}
For \(p=1\) or \(2\le p<\infty\), every individually eventually positive \(C_0\)-semigroup on \(L^p(\M,\tau)\) satisfies \(s(A)=\omega_0(T)\).
\end{corollary}
\begin{proof}
Suppose \(s(A)<c<\omega_0(T)\). Write \(S(t)=e^{-ct}T(t)\) and \(G=A-c\). We claim that
\begin{equation}\label{eq:primitive}
                  \sup_{b>0}\left\|\int_0^b S(t)\,dt\right\|<\infty .
\end{equation}
For \(x\ge0\), take \(t_x\) as in the definition of individual eventual positivity. Then \(w=S(t_x)x\in\pc_S\). Since \(s(G)<0\), Lemma~\ref{lem:cone} at zero yields
\[
 0\le\int_{t_x}^b S(t)x\,dt\le R(0,G)w\qquad(b\ge t_x).
\]
Monotonicity of the norm and local boundedness now bound the primitives on \(x\), uniformly in \(b\). Decomposition into four positive parts gives pointwise boundedness on \(E\), so the uniform boundedness principle proves \eqref{eq:primitive}. Each interval integral in \eqref{eq:local} is a difference of two primitives.
Proposition~\ref{pr:reduction} now implies boundedness of \(S\), contradicting \(\omega_0(S)>0\).
\end{proof}

\begin{corollary}\label{cor:uniform}
For \(1\le p<\infty\), if \(T(t)\) is positive for every \(t\ge t_0\) with a common \(t_0\), then \(s(A)=\omega_0(T)\).
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:above} it remains to consider \(1<p<2\). By reflexivity, the adjoint semigroup is strongly continuous on \(L^q(\M,\tau)\), with generator \(A'\). It is positive for \(t\ge t_0\) by duality of the positive cones. Since \(q>2\), Corollary~\ref{cor:above} applies. The assertion follows from \(\|T(t)'\|=\|T(t)\|\) and \(\sigma(A')=\sigma(A)\) for the Banach space adjoint.
\end{proof}

\section{The convolution estimate for \texorpdfstring{\(p>2\)}{p > 2}}\label{sec:above}

We prove Theorem~\ref{th:conv} for \(p>2\). Throughout this section let
\[
 \beta=\frac{p-2}{2}>0,\qquad q=\frac{p}{p-1}.
\]
We write \(\lesssim\) for an inequality up to a factor depending only on \(p\). The pairing between \(E\) and \(E'\) is bilinear. Consider the form
\[
 \B(f,g)=\int_I\!\int_I \tau\big((K_{t-s}f(s))g(t)\big)\,ds\,dt .
\]
Since \(\sup_r\|K_r\|\le1\) and \(|I|=1\),
\begin{equation}\label{a:trivial}
 |\B(f,g)|\le \|f\|_{L^1(I;E)}\|g\|_{L^1(I;E')}
 \le \|f\|_{\LP^p}\|g\|_{\LP^q}.
\end{equation}
By duality and decomposition of the real and imaginary parts into positive parts, it suffices to test on positive \(x,y\) in the unit balls of \(\LP^p,\LP^q\). Let \(R=\varepsilon^{-\alpha_p}\). The part of \(x\) on the set \(\{\|x(s)\|_p>R\}\) contributes at most \(R^{1-p}\le\varepsilon^{\alpha_p}\) by the first inequality in \eqref{a:trivial}. We are left with
\begin{equation}\label{a:test}
 x,y\ge0,\qquad \|x\|_{\LP^p}\le1,\qquad
 \|x\|_{\infty,p}\le R,\qquad \|y\|_{\LP^q}\le1 .
\end{equation}
We may take \(x,y\) simple in time with bounded values of finite spectrum and finite trace support. First average over finite partitions of \(I\) and then approximate each value from below by spectral step functions. These operations preserve the indicated bounds, and convergence in \(\LP^p,\LP^q\) suffices by \eqref{a:trivial}.

The proof compares the spectral scales of \(x\) and \(y^{q-1}\) with two fixed weights. We group the terms by the difference \(d\) between the resulting scale indices. A weighted \(L^2\) estimate gives decay \(2^{-\beta d}\) as \(d\to+\infty\). For the other direction we use \eqref{eq:ass} to construct a nonnegative trigonometric polynomial. Its Fourier coefficients control the mixed terms in the two spectral decompositions.

\subsection{Triangular truncation and a weighted square estimate}

We recall a bound that will be used for rectangular matrices as well as for individual operators. If \((P_a)_a\) and \((R_b)_b\) are two finite families of projections, indexed by integers and pairwise orthogonal within each family, then
\begin{equation}\label{a:tri}
 \left\|\sum_{a\le b}P_a zR_b\right\|_r\le C_r\|z\|_r,
 \qquad 2\le r<\infty .
\end{equation}
Here \(C_r\) is independent of the algebra. To see this, write \(W=\sum_{a\le b}P_a zR_b\). Orthogonality gives \(C_2=1\). For \(b\le c\),
\[
 R_b W^*W R_c=R_b W^*zR_c.
\]
Thus the upper triangle of \(W^*W\) is that of \(W^*z\). The strictly lower triangle follows by taking adjoints. Diagonal compression is contractive, as one sees by first compressing to the sum of the projections and then averaging conjugations by signs. Consequently, a bound in \(L^r\) gives
\[
 \|W\|_{2r}^2=\|W^*W\|_r\le (2C_r+1)\|W^*z\|_r
       \le (2C_r+1)\|W\|_{2r}\|z\|_{2r}.
\]
Iteration and complex interpolation of tracial \(L^r\)-spaces \cite{px} prove \eqref{a:tri}. The proof applies in every matrix amplification, hence also to rectangular corners. Translating the indices gives the same bound for shifted or strict cuts.

The next lemma is the Hilbert space case of the noncommutative factorization principle in \cite[Proposition~6.5 and Theorem~6.6]{px}. For a projection \(e\) of finite trace and \(v\in E_+\) with \(\|v\|_p\le1\), the operator to which it applies is
\[
 z\longmapsto \big(v^\beta K_rz,(K_rz)v^\beta\big)_{r\in[-1,1]}
 \quad\text{from } eEe\ \text{to } L^2([-1,1];L^2\oplus_2 L^2),
\]
where the spatial \(L^2\)-spaces are over \((\M,\tau)\). We include the short proof to control the norm and support of the weight.

\begin{lemma}\label{a:weight}
Let \(v\in E_+\) with \(\|v\|_p\le1\), and let \(e\) be a projection of finite trace. There is a positive \(u\in eEe\) with support \(e\) and \(\|u\|_p\lesssim1\) such that for every \(z\in eEe\),
\begin{equation}\label{a:hil}
 \int_{-1}^1\!\big(\|v^\beta K_r z\|_2^2+\|(K_r z)v^\beta\|_2^2\big)\,dr
 \lesssim \|u^\beta z\|_2^2+\|z u^\beta\|_2^2=:L_u(z)^2 .
\end{equation}
\end{lemma}
\begin{proof}
Denote the left side by \(H(z)\). H\"older's inequality gives \(H(z)\le4\|z\|_p^2\) since \(\beta/p+1/p=1/2\). For a finite self-adjoint family \((z_l)_l\subset eEe\) and independent Rademacher signs \(\epsilon_l\), orthogonality, Jensen's inequality and the noncommutative Khintchine inequality \cite[Theorem~6.1(i), (6.4)]{px} give
\[
 \sum_l H(z_l)=\mathbb E H\left(\sum_l\epsilon_l z_l\right)
 \lesssim \mathbb E\left\|\sum_l\epsilon_l z_l\right\|_p^2
 \lesssim\left\|\sum_l z_l^2\right\|_{p/2}.
\]
Here we used the \(p\)-th moment to bound the second moment of the Rademacher sum. For related interpolation estimates see \cite[\S4]{pisier}. The last norm equals \(\sup_{k\in\mathcal D}\tau(k\sum_l z_l^2)\), where \(\mathcal D\) is the positive unit ball of \(L^{p/(p-2)}(e\M e)\). There is a common \(k\in\mathcal D\) such that \(H(z)\le C_p\tau(kz^2)\) for every self-adjoint \(z\in eEe\). Indeed, for a finite family, if the compact convex set
\[
 \big\{(C_p\tau(kz_l^2)-H(z_l))_l:k\in\mathcal D\big\}
\]
missed the positive orthant, strict separation would give nonnegative coefficients \(a_l\) contradicting the preceding estimate for \((\sqrt{a_l}z_l)_l\). Weak compactness of \(\mathcal D\) now gives the assertion for all \(z\).

Add to \(k\) a positive multiple of \(e\) of norm at most one in \(L^{p/(p-2)}\) and put \(u=k^{1/(p-2)}\) for the enlarged \(k\). Then \(\|u\|_p\le2^{1/(p-2)}\), and \(u\) has support \(e\). Applying the bound to the real and imaginary parts of \(z\) and using
\[
 (\Rea z)^2+(\operatorname{Im}z)^2=(z^*z+zz^*)/2
\]
gives \eqref{a:hil}.
\end{proof}

\subsection{The two weights and the spectral decomposition}

Fix \(x,y\) as in \eqref{a:test} with the finite approximations described above. Let \(e\) be the join of the supports of the values of \(x\). Take
\[
 v=\left(\int_I y(t)^q\,dt\right)^{1/p}
\]
and let \(u\) be given by Lemma~\ref{a:weight} for \(v,e\). We have \(\|v\|_p\le1\), and the support of \(v\) contains that of \(y(t)\) almost everywhere.

We first express the error in the order bound by a single positive linear functional on \(\LP^q\). Put
\[
 D_*=\int_{-1}^1 D_r\,dr,\qquad
 Z=\int_{-1}^1 K_r u\,dr+\|u\|_p D_*,\qquad
 \Lambda(g)=\tau\left((D_*+Z)\int_I g(t)\,dt\right).
\]
By \eqref{eq:ass}, \(Z\ge0\) and \(\|D_*+Z\|_p\lesssim\varepsilon\). For \(0\le g\in\LP^q\), \(f\in L^\infty(I;E)\) and \(a\ge0\), we have
\begin{align}
 \B(f,g)&\ge-\|f\|_{\infty,p}\Lambda(g) &&(f\ge0),\label{a:lower}\\
 \B(f,g)&\lesssim a\Lambda(g) &&(0\le f(s)\le a u).\label{a:upper}
\end{align}
For \eqref{a:lower} use \(\int_I D_{t-s}\,ds\le D_*\). Also \(\int_I K_{t-s}u\,ds\le Z\), since \(K_r u+\|u\|_pD_r\) is positive and \([t-1,t]\subset[-1,1]\). Applying \eqref{a:lower} to \(au-f\) proves \eqref{a:upper}. The linearity of \(\Lambda\) will allow us to sum the errors before taking norms.

Write \(P_k,Q_k\) for the spectral projections of \(u,v\) on \([2^k,2^{k+1})\), respectively. Similarly, let \(R_m(s)\) and \(S_n(t)\) be the spectral projections of \(x(s)\) and \(y(t)^{q-1}\) on the corresponding intervals of indices \(m,n\). To keep the number of nonzero bands finite, set \(P_k=Q_k=0\) for \(|k|>M\) for the time being. Suppressing the time variables, let
\begin{equation}\label{a:bands}
 X_i=\sum_m P_{m-i}x^{1/2}R_m,\qquad
 Y_j=\sum_n Q_{n-j}y^{1/2}S_n,\qquad i,j\in\Z .
\end{equation}
We write \(X=\sum_i X_i\), \(X_{\ge i}=\sum_{l\ge i}X_l\), and similarly for other ranges of indices and for \(Y\). Put \(C_M=\sum_{|k|\le M}P_k\). Since \(C_M\uparrow e\), we have \(XX^*=C_MxC_M\) and, at each value of the simple function \(x\),
\[
 \|x-C_MxC_M\|_p\le
 \|(e-C_M)x\|_p+\|C_M x(e-C_M)\|_p
 \le 2\|x\|_\infty \tau(e-C_M)^{1/p}\longrightarrow0 .
\]
Thus \(XX^*\to x\) in \(\LP^p\). The support of \(v\) is the join of the supports of the finitely many values of \(y\) on sets of positive measure. In particular it has finite trace, and the same argument with \(Q_k\) gives \(YY^*\to y\) in \(\LP^q\). All estimates below are independent of \(M\).

By \eqref{a:tri}, \(\|X_{\ge i}(s)\|_{2p}\lesssim\|x(s)\|_p^{1/2}\) and \(\|Y_{\ge j}\|_{\LP^{2q}}\lesssim1\). The same bounds hold for the complementary cuts. We also have
\begin{equation}\label{a:head}
 X_{\le0}X_{\le0}^*\lesssim u .
\end{equation}
Indeed, the blocks in \(X_i\) have orthogonal left and right supports, so \(\|u^{-1/2}X_i\|_\infty\le 2^{(i+1)/2}\). Sum this bound for \(i\le0\). Negative powers here and below are taken on the relevant spectral supports.

\subsection{Estimates for the test function}

Put \(g_j=Y_jY_j^*\) and \(g_{\ge j}=Y_{\ge j}Y_{\ge j}^*\). Products of partial sums such as \(g_{\ge j}\) include the mixed terms. Since \(g_j=\sum_n Q_{n-j}y S_n Q_{n-j}\) and \(2^n y S_n\le y^qS_n\), our choice of \(v\) gives
\begin{equation}\label{a:pinch}
 \sum_j2^j\int_I g_j(t)\,dt
 \le\sum_r2^{-r}Q_r\left(\int_I y(t)^q\,dt\right)Q_r
 \le 2v^{p-1}.
\end{equation}
Let \(\widehat Y_j\) denote either \(Y_{\ge j}\) or \(Y_{>j}\). Weighted Cauchy--Schwarz applied to \(\widehat Y_j^*\) on vectors gives
\[
 \widehat Y_j\widehat Y_j^*\le C\sum_{l\ge j}2^{(l-j)/2}g_l .
\]
Since \(\sum_{j\le l}2^j2^{(l-j)/2}\lesssim 2^l\), we deduce from \eqref{a:pinch} that
\begin{equation}\label{a:cost}
 \sum_j2^j\Lambda(g_j+\widehat Y_j\widehat Y_j^*)\lesssim\varepsilon .
\end{equation}
Although only finitely many \(Y_l\) are nonzero, the tails \(\widehat Y_j\) may be nonzero for arbitrarily negative \(j\). The interchange of sums above follows from Tonelli's theorem applied after the positive functional \(\Lambda\).
We will also use
\begin{equation}\label{a:gq}
 \sum_j\|g_j\|_{\LP^q}^q\le1.
\end{equation}
Indeed, the terms in \(g_j\) are supported on disjoint projections for fixed \(j\). For fixed \(n\), diagonal compression of \(y S_n\) by the \(Q_r\) is contractive in \(L^q\). It follows that
\[
 \sum_j\|g_j(t)\|_q^q
 =\sum_n\sum_r\|Q_r y S_n Q_r\|_q^q
 \le \sum_n\|yS_n\|_q^q=\tau(y(t)^q).
\]

For each \(j\), let \(W_j\) be the sum of an arbitrary subset of the \(Y_l\). We claim that
\begin{equation}\label{a:inverse}
 \sum_j 2^{-2\beta j}\|v^{-\beta}Y_j W_j^*\|_{\LP^2}^2\lesssim1 .
\end{equation}
For fixed \(n\), \(W_j S_n\) is \(y^{1/2}S_n\) multiplied on the left by a projection, so \(\|W_j S_n\|_\infty\le 2^{(n+1)(p-1)/2}\). In \(Y_j W_j^*\), the terms indexed by \(n\) have orthogonal left supports \(Q_{n-j}\), which commute with \(v\). Thus
\begin{align*}
 2^{-2\beta j}\|v^{-\beta}Y_j W_j^*\|_2^2
 &\le \sum_n 2^{-2\beta n}2^{(n+1)(p-1)}
             \|Q_{n-j}y^{1/2}S_n\|_2^2\\
 &\lesssim \sum_n 2^n\|Q_{n-j}y^{1/2}S_n\|_2^2 .
\end{align*}
Summing in \(j\), then integrating in \(t\), proves \eqref{a:inverse} because \(2^ny S_n\le y^q S_n\).

\subsection{Polar decomposition on the input side}

Take \(\widehat X_i=X_{\ge i}\) or \(\widehat X_i=X_{>i}\). We need to estimate the products \(X_i \widehat X_i^*\) in two ways. For the order estimate we move the absolute value of each block of \(X_i\) to the other factor. To this end take the polar decompositions
\[
 P_{m-i}x^{1/2}R_m=U_{im}|P_{m-i}x^{1/2}R_m|
\]
and set
\[
 A_i=\sum_m2^{m/2}U_{im},\qquad
 H_i=\sum_m2^{-m/2}|P_{m-i}x^{1/2}R_m|.
\]
Orthogonality and the spectral bounds give
\begin{equation}\label{a:polar}
 X_i=A_i H_i,\qquad A_i A_i^*\le 2^i u,\qquad
 \sum_i H_i^2\le 2e.
\end{equation}
For the middle inequality, use \(U_{im}U_{im}^*\le P_{m-i}\) and \(2^{m-i}P_{m-i}\le uP_{m-i}\). For the last, sum first in \(i\) inside each \(R_m\), obtaining the bound \(2^{-m}R_m xR_m\le 2R_m\). Define
\[
 B_i=\widehat X_iH_i,\qquad h_i=B_iB_i^*,\qquad z_i=X_i \widehat X_i^*=A_i B_i^* .
\]

\begin{lemma}\label{a:input}
For either choice of the cut \(\widehat X_i\), uniformly in \(M\),
\begin{align}
 \Big\|\sum_{i\ge1}h_i(s)\Big\|_p&\lesssim\|x(s)\|_p,\qquad
 \sum_{i\ge1}\|h_i\|_{\LP^p}^p\lesssim1,\label{a:hsum}\\
 \sum_{i\ge1}2^{2\beta i}\int_I\!\big(L_u(z_i)^2+L_u(h_i)^2\big)\,ds
 &\lesssim1 .\label{a:hweight}
\end{align}
\end{lemma}
\begin{proof}
For each \(s\), form the row \([x^{1/2}H_i]_{i\ge1}\). Its squared \(L^{2p}\)-norm is
\[
 \Big\|x^{1/2}\Big(\sum_{i\ge1}H_i^2\Big)x^{1/2}\Big\|_p\le2\|x(s)\|_p .
\]
The passage to \([\widehat X_iH_i]_i\) is a triangular truncation. In fact, with row projections \(P_r\) and column projections \(R_m\) in the \(i\)-th column, the retained blocks are those with \(r\le m-i\), or \(r<m-i\) in the strict case, since \(H_i\) commutes with the \(R_m\). Group the column projections with the same \(m-i\) and apply \eqref{a:tri}. Multiplying the resulting row by its adjoint gives the first bound in \eqref{a:hsum}. Multiplying in reverse order and compressing to the block diagonal gives the second after integration, since \(\|B_i^*B_i\|_p=\|h_i\|_p\). In particular,
\[
     \Big\|\sum_{i\ge1} h_i\Big\|_{\LP^p}\lesssim1,\qquad
     \sup_{i\ge1}\|h_i\|_{\infty,p}\lesssim R .
\]

Let \(P'_{m-i}\) denote \(P_{\le m-i}=\sum_{r\le m-i}P_r\) or \(P_{<m-i}\), according to the cut. Direct multiplication yields
\begin{align*}
 z_i&=\sum_m P_{m-i}xR_m P'_{m-i},\\
 h_i&=\sum_m 2^{-m}P'_{m-i}xR_m P_{m-i} R_m xP'_{m-i}.
\end{align*}
The terms in \(z_i\) have orthogonal left supports, also after multiplication on either side by \(u^\beta\). The right supports are contained in \(P_{\le m-i}\). Hence
\[
 2^{2\beta i} L_u(z_i)^2
 \lesssim\sum_m 2^{2\beta m}\|P_{m-i}xR_m\|_2^2.
\]
The sum of the right side over \(i\) is bounded by \(C_p\tau(x^p)\) since \(2\beta+2=p\).

For \(h_i\), expand the leftmost \(P'_{m-i}\) as \(\sum_{a\ge0}P_{m-i-a}\), dropping \(a=0\) for the strict cut. For fixed \(a\), after left multiplication by \(2^{\beta i}u^\beta\), the \(m\)-th term has \(L^2\)-norm at most
\[
 2^{1+\beta} 2^{-\beta a}2^{\beta m}\|P_{m-i}R_m x\|_2 ,
\]
by \(\|2^{-m}x R_m\|_\infty\le2\). For this \(a\) the left supports are orthogonal in \(m\). Squaring and adding in \(m,i\) gives a bound \(C_p 2^{-2\beta a}\tau(x^p)\). The triangle inequality in \(\ell^2(L^2)\) now allows us to sum in \(a\), since \(\beta>0\). Self-adjointness of \(h_i\) gives the same estimate on the right. Integration in \(s\) proves \eqref{a:hweight}.
\end{proof}

\subsection{Estimates at a fixed difference of indices}

Suppose \(f\in\LP^p\) takes values in \(eEe\) and \(g\in\LP^2\) is supported on both sides by \(\sum_{|k|\le M}Q_k\). On that projection \(v^{-\beta}\) is bounded, and the finite trace of the projection gives \(g\in\LP^q\) by H\"older's inequality. Both weighted norms below are finite. Then
\begin{equation}\label{a:bilhil}
 |\B(f,g)|\lesssim
 \left(\int_I L_u(f(s))^2\,ds\right)^{1/2}
 \min\big\{\|v^{-\beta}g\|_{\LP^2},\|g v^{-\beta}\|_{\LP^2}\big\}.
\end{equation}
Indeed, insert \(v^\beta v^{-\beta}\) between \(K_{t-s}f(s)\) and \(g(t)\) under the trace. Cauchy--Schwarz on \(I^2\) and \eqref{a:hil} give the first bound since \(t-s\in[-1,1]\). Cyclicity of the trace gives the second. In our applications \(g\) is bounded and supported on a projection of finite trace.

For a fixed \(d\in\Z\), set \(j=i-d\) in sums over \(i\). Combining \eqref{a:bilhil} with \eqref{a:inverse} and \eqref{a:hweight} by Cauchy--Schwarz in \(i\) yields
\begin{equation}\label{a:gain}
 \sum_{i\ge1}|\B(f_i,Y_j W_j^*)|\lesssim 2^{-\beta d},
 \qquad f_i\in\{z_i,z_i^*,h_i\}.
\end{equation}
The factor is \(2^{-\beta i}2^{\beta j}=2^{-\beta d}\). The same bound holds with \(W_j Y_j^*\) in place of \(Y_jW_j^*\). The subset defining \(W_j\) in \eqref{a:inverse} may depend on \(j\) and \(d\).

\begin{lemma}\label{a:tails}
Write \(d_-=\max\{-d,0\}\). For \(j=i-d\) and either choice \(\widehat Y_j=Y_{\ge j}\) or \(\widehat Y_j=Y_{>j}\), we have
\[
 \sum_{i\ge1}\B(h_i,g_j+\widehat Y_j\widehat Y_j^*)\le C_p(1+d_-^2).
\]
\end{lemma}
\begin{proof}
By \eqref{a:trivial}, H\"older's inequality in the indices, \eqref{a:hsum} and \eqref{a:gq}, we have
\begin{equation}\label{a:single}
 \sum_{i\ge1}|\B(h_i,g_{i+b})|\lesssim1 \qquad(b\in\Z).
\end{equation}
This deals with \(g_j\). For the other term write \(\widehat Y_j=Y_{\ge k}\), where \(k=i-d\) or \(i-d+1\).

If \(k\le i\), use the identity
\[
 g_{\ge k}=YY^*-Y_{<k}Y^*-Y Y_{<k}^*+Y_{<k}Y_{<k}^* .
\]
The contribution of \(YY^*\) is bounded by \eqref{a:trivial} and the bound on \(\sum_i h_i\) in \eqref{a:hsum}. In each remaining term expand one occurrence of \(Y_{<k}\) into \(Y_l\) and group by \(a=i-l\ge1\). For fixed \(a\), the condition \(l<k\) is \(a>d\) or \(a>d-1\), respectively, independently of \(i\). In \eqref{a:gain} the other factor may be \(Y\) or \(Y_{<k}\) since \(k=l+a-d\) or \(l+a-d+1\). Thus \eqref{a:gain} bounds the total by \(C_p\sum_{a\ge1}2^{-\beta a}\).

If \(k=i+m\) with \(m>0\), the order inequality
\[
 g_{\ge k}\le 2g_{\ge i}+2m\sum_{l=i}^{i+m-1}g_l
\]
follows by subtracting the intervening \(m\) terms from \(Y_{\ge i}\) and applying Cauchy--Schwarz. By \eqref{a:lower} and \eqref{a:hsum}, the functional \(\B(h_i,\cdot)+C_pR\Lambda\) is positive for a common choice of \(C_p\). Apply it to this inequality, drop the nonnegative correction on the left, and sum in \(i\). We have treated \(g_{\ge i}\) in the first case. The sum over the \(m\) intervening indices is bounded by \(C_p m^2\) including the factor \(2m\), by \eqref{a:single}. The remaining correction terms are bounded by \(C_p(1+m^2)R\varepsilon\) by \eqref{a:cost}, since all indices there are at least one. Since \(R\varepsilon\le1\) and \(m\le1+d_-\) in this case, the result follows. In particular the bound is uniform for \(d\ge0\).
\end{proof}

\subsection{The mixed terms and the final summation}

\begin{proof}[Proof of Theorem~\ref{th:conv}]
Since
\[
 XX^*\le 2X_{\le0}X_{\le0}^*+2X_{\ge1}X_{\ge1}^*,
\]
we may apply \eqref{a:lower} to the positive difference. Its \(\|\cdot\|_{\infty,p}\)-norm is at most \(C_pR\) by \eqref{a:tri} and \eqref{a:test}, and \(\Lambda(YY^*)\lesssim\varepsilon\). Thus \eqref{a:upper} and \eqref{a:head} give
\[
 \B(XX^*,YY^*)\le 2\B(X_{\ge1}X_{\ge1}^*,YY^*)+C_pR\varepsilon .
\]
Since \(\alpha_p<1/2\), we have \(R\varepsilon\le\varepsilon^{\alpha_p}\). To estimate the remaining term, write
\begin{align*}
 X_{\ge1}X_{\ge1}^*&=\sum_{i\ge1}\big(X_i X_{\ge i}^*+X_{>i}X_i^*\big),\\
 YY^*&=\sum_j\big(Y_jY_{\ge j}^*+Y_{>j}Y_j^*\big).
\end{align*}
Choose one term in each parenthesis and group the resulting pairings by \(d=i-j\). Write \(\Sigma_d\) for this sum at a fixed difference \(d\). Its first argument is \(z_i\) or \(z_i^*\), with the corresponding cut, and its second is \(Y_j\widehat Y_j^*\) or \(\widehat Y_jY_j^*\). By \eqref{a:gain}, \(|\Sigma_d|\lesssim 2^{-\beta d}\).

We need a second estimate for small or negative \(d\). Given \(\rho>0\), set
\[
 Z_i(\theta)=A_i+\rho e^{\mathrm i\theta}B_i,\qquad
 V_j(\varphi)=Y_j+e^{\mathrm i\varphi}\widehat Y_j,\qquad j=i-d .
\]
Let \(J=\{i\ge1:X_i\ne0\}\), a finite set. Both \(A_i\) and \(B_i\) vanish for \(i\ge1\) outside \(J\). By \eqref{a:polar} and \eqref{a:hsum}, \(\|Z_i Z_i^*\|_{\infty,p}\lesssim 2^i+R\rho^2\). Hence, by \eqref{a:lower}, the trigonometric polynomial
\[
 \sum_{i\in J}\left[
  \B(Z_i Z_i^*,V_j V_j^*)+
  C_p(2^i+R\rho^2)\Lambda(V_j V_j^*)\right]
\]
is real and nonnegative for \(C_p\) sufficiently large. The correction term is independent of \(\theta\). To identify the relevant coefficients, expand
\begin{align*}
 Z_i Z_i^*&=A_i A_i^*+\rho^2 h_i+
         \rho e^{-\ii\theta}z_i+\rho e^{\ii\theta}z_i^*,\\
 V_j V_j^*&=g_j+\widehat Y_j\widehat Y_j^*
 +e^{-\ii\varphi}Y_j\widehat Y_j^*+e^{\ii\varphi}\widehat Y_jY_j^* .
\end{align*}
By bilinearity the coefficient of \(e^{-\ii(\theta+\varphi)}\) is
\(\rho\sum_{i\in J}\B(z_i,Y_j\widehat Y_j^*)\). Changing the signs selects the other three pairings, with the cuts chosen for each pairing. In each case we obtain \(\rho\Sigma_d\). Integrating the nonnegative polynomial against a character of modulus one bounds the modulus of this coefficient by the constant coefficient.

Put \(G_j=g_j+\widehat Y_j\widehat Y_j^*\). The constant coefficient from the first term in brackets is
\[
 \sum_{i\ge1}\B(A_i A_i^*,G_j)+\rho^2\sum_{i\ge1}\B(h_i,G_j).
\]
By \eqref{a:polar} and \eqref{a:upper}, the first sum is bounded above by \(C_p\sum_i2^i\Lambda(G_j)\). Lemma~\ref{a:tails} bounds the second sum. For the correction use \(2^i+R\rho^2\le(1+R\rho^2)2^i\). Since \(2^i=2^d2^j\), \eqref{a:cost} yields
\[
 \rho|\Sigma_d|\lesssim(1+R\rho^2)\varepsilon 2^d+\rho^2(1+d_-^2).
\]
Put \(d_0=\lfloor\log_2(1/\varepsilon)/(p-1)\rfloor\). For \(d\le d_0\), choose
\[
  \rho=\frac{(\varepsilon 2^d)^{1/2}}{1+d_-}.
\]
The identity \(1-\alpha_p-1/(p-1)=\alpha_p\) gives
\(R\rho^2\le R\varepsilon 2^{d_0}\le\varepsilon^{\alpha_p}\). Dividing by \(\rho\), we obtain
\[
 |\Sigma_d|\lesssim (1+d_-)\sqrt{\varepsilon\,2^d}\qquad(d\le d_0).
\]
For \(d>d_0\), use \eqref{a:gain}. As \(d_0\ge0\), we obtain
\begin{align*}
 \sum_d |\Sigma_d|
 &\lesssim\sqrt\varepsilon\left(
       \sum_{d<0}(1-d)2^{d/2}+\sum_{0\le d\le d_0}2^{d/2}\right)
       +\sum_{d>d_0}2^{-\beta d}\\
 &\lesssim\sqrt\varepsilon\,2^{d_0/2}+2^{-\beta d_0}
 \lesssim\varepsilon^{\alpha_p}.
\end{align*}
Here \(\beta/(p-1)=\alpha_p\). The estimate holds for all four choices of terms. Passing to the limit \(M\to\infty\) in the full form gives the upper bound for \(\B(x,y)\). The lower bound follows from \eqref{a:lower} since \(R\Lambda(y)\lesssim R\varepsilon\le\varepsilon^{\alpha_p}\). The initial truncation and duality complete the proof.
\end{proof}

\section{Counterexamples for \texorpdfstring{\(1<p<2\)}{1 < p < 2}}\label{sec:below}

We first construct the example on a finite type~I algebra. This allows us to separate the growth mechanism from the passage to the hyperfinite factor. Throughout Sections~\ref{sec:below} and~\ref{sec:factor}, let \(\gamma\) be the unique positive solution of \(2\int_0^1 e^{-\gamma s}\,ds=1\). Indeed the left-hand side decreases continuously from \(2\) to zero.

\begin{theorem}\label{b:example}
Let \(1<p<2\). There exist a finite type~I von Neumann algebra \(\A\) with a faithful normal tracial state \(\tau\) and a real \(C_0\)-semigroup \(T\) on \(L^p(\A,\tau)\) with generator \(A\) having the following properties. Write \(P f=\tau(f)\one\).
\begin{enumerate}
\item[\rm (i)] \(\sigma(A)=\{0\}\). Zero is a simple pole of the resolvent with spectral projection \(P\). The semigroup satisfies the Kreiss condition.
\item[\rm (ii)] Each \(T(t)\) fixes \(\one\) and preserves \(\tau\). Every \(0\ne f\ge0\) satisfies
\[
 T(t)f\ge\tfrac12\tau(f)\one\quad\text{for all sufficiently large }t,
\]
but \(T(t)\) fails to be a positive operator for every \(t>0\).
\item[\rm (iii)] For \(t\ge0\) we have \(e^{\gamma t}\le\|T(t)\|\le C_p e^{\gamma t}\). Moreover \(e^{-\gamma t}T(t)\) converges strongly to zero.
\item[\rm (iv)] For all \(t\ge1\),
\begin{equation}\label{b:rates}
 \|T(t)-P\|_{p\to1}+\|T(t)-P\|_{\infty\to\infty}
 \le C_p(1+t)^{1/p}2^{-(3-1/p)t}.
\end{equation}
There exists \(f\ge0\) with \(\tau(f)=1\) such that \(T(t)f\ge\one/2\) for all \(t\ge0\) and
\begin{equation}\label{b:single}
 \lim_{t\to\infty} t^{-1}\log\|T(t)f\|_p=\gamma,\qquad
 \lim_{t\to\infty}\|T(t)f-Pf\|_1=0 .
\end{equation}
\end{enumerate}
\end{theorem}

We will use two features of \(1<p<2\). The first is that \(2(p-1)<p\), so a dual vector of substantial \(L^q\)-norm can have very small \(L^2\)-norm. The second is that \(N^{1/2-1/p}\) tends to zero. This makes a cyclic average small on the coefficients used below. Our construction uses both features to obtain small resolvents and large orbits from the same family of operators.

\subsection{Estimates for free sums}\label{b:free}

Throughout this section \(q=p/(p-1)>2\), and the norms on \(\ell^r_N\) use counting measure. We write \(\tau\) for the local tracial states when the algebra is clear. Constants \(C_p\) may change from line to line and depend only on \(p\).

Let \(\N\) be the reduced free product of finitely many von Neumann algebras \(\N_i\) with faithful normal tracial states. We recall two estimates for centered self-adjoint \(z_i\in\N_i\). The first is the free sum estimate of Voiculescu, see \cite[inequality \((V_\infty)\)]{jpx}. We include the proof to obtain its one-sided version. We have
\begin{equation}\label{b:freeupper}
 \Big\|\sum_i z_i\Big\|_\infty
 \le \max_i\|z_i\|_\infty+2\Big(\sum_i\|z_i\|_2^2\Big)^{1/2}.
\end{equation}
If \(z_i\ge-m_i\one\) for \(m_i\ge0\), then
\begin{equation}\label{b:freelower}
 \sum_i z_i\ge
 -\left(\max_i m_i+2\Big(\sum_i\|z_i\|_2^2\Big)^{1/2}\right)\one .
\end{equation}
Indeed, represent \(\N\) by left multiplication on \(L^2(\N)\), and let \(P_i\) project onto the closed span of the reduced words starting in factor \(i\). Multiplication by \(z_i\) on the orthogonal complement of this span, including the vacuum, prefixes the vector \(z_i\) to each word. Consequently
\[
 z_i=P_i z_i P_i+U_i+U_i^*,\qquad
 U_i=P_i z_i(1-P_i),\qquad \|U_i\|\le\|z_i\|_2.
\]
The ranges of the \(U_i\) are orthogonal. The diagonal terms are supported on orthogonal projections and \(P_i z_i P_i\ge-m_iP_i\). These assertions imply both estimates.

\begin{lemma}\label{b:moments}
Under the same assumptions,
\begin{align}
 \Big\|\sum_i z_i\Big\|_p
 &\le 2\Big(\sum_i\|z_i\|_p^p\Big)^{1/p},\label{b:small}\\
 \Big\|\sum_i z_i\Big\|_q
 &\le C_p\left[
 \Big(\sum_i\|z_i\|_q^q\Big)^{1/q}+
 \Big(\sum_i\|z_i\|_2^2\Big)^{1/2}\right].\label{b:large}
\end{align}
\end{lemma}
\begin{proof}
Consider the map \((x_i)\mapsto\sum_i(x_i-\tau(x_i)\one)\) from the direct sum equipped with the sum trace into the free product. Its norm is at most \(2\) on \(L^1\) and at most \(1\) on \(L^2\) by orthogonality. Complex interpolation of tracial \(L^r\)-spaces \cite{px} gives \eqref{b:small}.

For \eqref{b:large} normalize so that \(\sum_i\|z_i\|_q^q\le1\) and \(\sum_i\|z_i\|_2^2\le1\). Put \(e_i=\one_{\{|z_i|>1\}}\). Since \(\sum_i\tau(e_i)\le1\), applying \eqref{b:freeupper} to the centered projections gives \(\|\sum_i e_i\|_\infty\le4\). The map \((x_i)\mapsto\sum_i e_i x_i e_i\) has norm at most \(1\) on \(L^1\). Its norm on \(L^\infty\) is at most \(4\), by factoring through the row \([e_i]_i\), the diagonal matrix with entries \(x_i\), and the adjoint of the row. Interpolation yields \(\|\sum_i e_i z_i e_i\|_q\le4\).

The centered parts of \(z_i(1-e_i)\) have operator norms at most \(2\) and the sum of their variances is at most \(1\). Their sum has operator norm at most \(4\) by \eqref{b:freeupper}. The means removed have absolute values summing to at most \(\sum_i\tau(|z_i|e_i)\le1\), since the \(z_i\) are centered. This proves \eqref{b:large}.
\end{proof}

\subsection{A pair of biorthogonal families}\label{b:families}

For integers \(J\ge2\) and \(L\ge1\), choose a nonnegative random variable \(H\) with distribution
\[
 \mathbb P(H=2^k)=2^{-kp}\quad(J\le k<J+L),\qquad
 \mathbb P(H=0)=1-\sum_{k=J}^{J+L-1}2^{-kp}.
\]
Writing \(\tau\) for expectation, set
\[
 Z=L^{-1/p}H,\quad Y=Z-\tau(Z)\one,\quad
 W=\frac{Z^{p-1}-\tau(Z^{p-1})\one}{1-\tau(Z)\tau(Z^{p-1})}.
\]
We have \(\|Z\|_p=1\) and \(\tau(Z^r)=L^{-r/p}\sum_{k=J}^{J+L-1}2^{-k(p-r)}\le C_{p,r}2^{-J(p-r)}\) for \(0<r<p\), uniformly in \(L\). Since \(\|Z^{p-1}\|_q=1\), the numerator in \(W\) has \(L^q\)-norm at most \(1+\tau(Z^{p-1})\). For \(J\ge J_0(p)\) we may ensure simultaneously that the denominator is at least \(1/2\) and \(\tau(Z^{p-1})\le1/2\). Then \(\tau(YW)=1\) and
\begin{equation}\label{b:dual}
 \|W\|_q\le3,\qquad W\ge-\eta_J\one,\qquad
 \|W\|_2\le\eta_J,\qquad \eta_J=C_p2^{-J(2-p)/2}.
\end{equation}
For the last inequality we used \(2(p-1)<p\).

Take the free product of \(N\) copies of the commutative algebra carrying this distribution. Denote the resulting tracial algebra by \(\N\) and the copies of \(H,Z,Y,W\) by \(H_i,Z_i,Y_i,W_i\), where \(i\in\Z/N\Z\). On \(E=L^p(\N,\tau)\) define the coefficient map \(F\) and the synthesis map \(D\) by
\[
 Fx=(\tau(xW_i))_i,\qquad Da=\sum_i a_iY_i .
\]
Centering and freeness imply
\[
 FD=\id_{\C^N},\qquad F\one=0,\qquad \tau(Da)=0 .
\]
By \eqref{b:small} and \eqref{b:freeupper}, applied separately to the real and imaginary parts when necessary,
\begin{equation}\label{b:synth}
 \|Da\|_p\le C_p\|a\|_{\ell^p},\qquad
 \|Da\|_\infty\le K_{J,L}\|a\|_{\ell^2},\qquad
 K_{J,L}=6(1+\|Y\|_\infty).
\end{equation}
Neither constant depends on \(N\). The following two estimates explain the distinct roles of \(L\) and \(J\).

\begin{lemma}\label{b:positive}
For every vector \(a\) with nonnegative entries,
\[
 Da\ge-C_pL^{-1/p}\|a\|_{\ell^p}\one .
\]
\end{lemma}
\begin{proof}
Assume \(\|a\|_{\ell^p}=1\). Write \(a_iH_i=U_i+V_i\) for the parts on \(\{a_iH_i\le1\}\) and \(\{a_iH_i>1\}\), respectively. For \(a_i>0\), summing over \(J\le k<J+L\) gives
\[
 \tau(U_i^2)=a_i^2\!\!\sum_{2^k\le1/a_i}\!2^{(2-p)k}\le C_p a_i^p,\qquad
 \tau(V_i)=a_i\!\!\sum_{2^k>1/a_i}\!2^{(1-p)k}\le C_p a_i^p .
\]
Both quantities vanish when \(a_i=0\). By \eqref{b:freeupper}, the sum of the centered \(U_i\) has operator norm at most \(1+2\sqrt{C_p}\). The sum of the centered \(V_i\) is bounded below by \(-\sum_i\tau(V_i)\one\ge-C_p\one\). Multiplication by \(L^{-1/p}\) proves the assertion.
\end{proof}

\begin{lemma}\label{b:coeff}
For \(\|x\|_p\le1\) we can write
\[
 Fx=a+b,\qquad \|a\|_{\ell^p}\le C_p,\qquad \|b\|_{\ell^2}\le C_p\eta_J .
\]
If \(x\ge0\), we can take \(a\ge0\) and \(b\) real.
\end{lemma}
\begin{proof}
For self-adjoint \(x\) and real \(h\), H\"older's inequality, \eqref{b:large} and \eqref{b:dual} imply
\[
 |\langle Fx,h\rangle|\le\Big\|\sum_i h_iW_i\Big\|_q
 \le C_p(\|h\|_{\ell^q}+\eta_J\|h\|_{\ell^2}).
\]
The right side is the support function of \(C_p(B_{\ell^p}+\eta_J B_{\ell^2})\), where \(B\) denotes a closed unit ball. Separation gives the required real decomposition. For general \(x\) apply this argument to its real and imaginary parts.

Suppose \(x\ge0\). For \(h\ge0\) with \(\|h\|_{\ell^2}\le1\), inequalities \eqref{b:freelower} and \eqref{b:dual} give \(\sum_i h_iW_i\ge-3\eta_J\one\). Since \(\tau(x)\le1\), testing against \(x\) yields \(\|(Fx)_-\|_{\ell^2}\le3\eta_J\). For the real decomposition above,
\[
 \|Fx-a_+\|_{\ell^2}
 \le \|(Fx)_-\|_{\ell^2}+\|(Fx)_+-a_+\|_{\ell^2}
 \le 3\eta_J+\|b\|_{\ell^2}.
\]
We may therefore use \(a_+\) as the first summand.
\end{proof}

\subsection{Exact biorthogonality in matrix algebras}\label{b:matrix}

The preceding estimates involve only finitely many columns at a time. We now realize the same bounds in matrix algebras. Exact biorthogonality will allow arbitrarily long products of transfers without accumulating approximation errors. Write \(\etr_d\) for the normalized trace on \(M_d=M_d(\C)\).

\begin{lemma}\label{lem:matrix}
For every fixed \(J\ge J_0(p)\), \(L\ge1\) and \(N\ge1\) there are a power of two \(d\), positive matrices \(Z_i\) of \(L^p\)-norm one and centered self-adjoint matrices \(W_i\) of \(L^q\)-norm at most \(4\), indexed by \(i\in\Z/N\Z\), with the following properties. If
\[
 Y_i=Z_i-\etr_d(Z_i)\one,\qquad Da=\sum_i a_iY_i,\qquad
 Fx=(\etr_d(xW_i))_i,
\]
then \(FD=\id_{\C^N}\), \(F\one=0\), \(\etr_d D=0\), and
\begin{equation}\label{b:matrixbounds}
 \|Da\|_p\le C_p\|a\|_{\ell^p},\qquad
 \|Da\|_\infty\le 2K_{J,L}\|a\|_{\ell^2}.
\end{equation}
The conclusions of Lemmas~\ref{b:positive} and~\ref{b:coeff} hold for these maps, with constants depending only on \(p\).
\end{lemma}

\begin{proof}
For each \(d\) choose a deterministic diagonal matrix \(H_d\) with diagonal entries in the support of \(H\), so that the empirical frequencies tend to the probabilities of the corresponding atoms. All atoms are present for \(d\) sufficiently large. For each polynomial in \(H_d\) both the normalized trace and the operator norm then converge to their counterparts for \(H\).

Let \(U_{i,d}\), \(i\in\Z/N\Z\), be independent Haar unitary matrices of size \(d\). By the strong asymptotic freeness theorem of Collins and Male \cite[Theorem~1.4]{cm}, we may fix a realization for which the family
\[
 H_{i,d}=U_{i,d}H_d U_{i,d}^*
\]
converges jointly in traces and operator norms of all noncommutative \(*\)-polynomials to \(u_iHu_i^*\). Here the \(u_i\) are free Haar unitaries, free from \(H\). These conjugates are free copies of \(H\). Indeed, in an alternating product of centered functions of the conjugates, neighboring distinct indices give centered words \(u_i^*u_j\) between centered functions of \(H\). The two outer unitary letters are centered as well, so the trace vanishes. From now on we restrict \(d\) to powers of two.

Normalize and center the matrices by setting
\[
 Z_{i,d}=\frac{H_{i,d}}{\|H_d\|_p},\qquad
 Y_{i,d}=Z_{i,d}-\etr_d(Z_{i,d})\one,\qquad
 W^0_{i,d}=
 \frac{Z_{i,d}^{p-1}-\etr_d(Z_{i,d}^{p-1})\one}
      {1-\etr_d(Z_{i,d})\etr_d(Z_{i,d}^{p-1})}.
\]
Since \(\|H_d\|_p\to L^{1/p}\) and \(\etr_d(H_d^r)\to\tau(H^r)\) for \(r=1,p-1\), the denominator defining \(W^0_{i,d}\) tends to \(1-\tau(Z)\tau(Z^{p-1})\ge1/2\). On the fixed finite support of \(H_d\), the function \(s^{p-1}\) agrees with a polynomial. Thus the families \(Z_{i,d},Y_{i,d},W^0_{i,d}\) converge jointly in the same sense to the free families of Section~\ref{b:families}.

To recover biorthogonality form the real matrix
\(G^{(d)}=(\etr_d(W^0_{i,d}Y_{j,d}))_{ij}\). It tends to the identity, so for large \(d\) we can put
\[
 W_{i,d}=\sum_l [(G^{(d)})^{-1}]_{il} W^0_{l,d}.
\]
These matrices are centered and self-adjoint, and \(\etr_d(W_{i,d}Y_{j,d})=\delta_{ij}\). For fixed \(N\) the corrections tend to zero in operator norm. In particular joint convergence still holds for the corrected families.

Put \(D_da=\sum_i a_iY_{i,d}\) and \(W_dh=\sum_i h_i W_{i,d}\). We claim that, for all sufficiently large \(d\), in addition to \eqref{b:matrixbounds} for \(D_d\) we have
\begin{align*}
 D_da&\ge-C_p L^{-1/p}\|a\|_{\ell^p}\one &&(a\ge0),\\
 \|W_dh\|_q&\le C_p\big(\|h\|_{\ell^q}+\eta_J\|h\|_{\ell^2}\big)
    &&(h\text{ real}),\\
 W_dh&\ge-4\eta_J\|h\|_{\ell^2}\one &&(h\ge0).
\end{align*}
For each fixed coefficient vector the \(L^r\)-norms, \(r=p,q\), converge by uniform polynomial approximation of \(s^{r/2}\) on a compact interval containing the spectra of the products \(B^*B\) for the sums \(B\) in question. For self-adjoint sums we also have convergence of the lower spectral edge, since
\[
 \inf\sigma(B)=c-\|c\one-B\|_\infty
\]
for any common upper bound \(c\) on the operator norms. These convergences are uniform on each fixed coefficient sphere. Indeed, the finitely many columns are uniformly bounded in operator norm as \(d\) varies, so the functions of the coefficients just considered are equicontinuous. The spheres are compact since \(N\) is fixed.

Apply \eqref{b:synth}, Lemma~\ref{b:positive} and the two estimates for sums of \(W_i\) in the proof of Lemma~\ref{b:coeff} to the limiting families. For the lower bounds take errors at most \(L^{-1/p}\) and \(\eta_J\) on the positive parts of the respective \(\ell^p\)- and \(\ell^2\)-unit spheres. For the \(L^q\)-bound use the sphere \(\|h\|_{\ell^q}+\eta_J\|h\|_{\ell^2}=1\). This proves the claim with constants independent of \(J,L,N\). The required matrix size may depend on all three parameters. The order bounds have been checked after correction, so no sign assumption on the inverse of \(G^{(d)}\) is needed.

By \eqref{b:dual} we can also ensure \(\|W_{i,d}\|_q\le4\). For the resulting coefficient map \(F\), the second bound in the claim gives the separation argument of Lemma~\ref{b:coeff} for every matrix input. If \(x\ge0\) and \(\|x\|_p\le1\), the last bound gives \(\|(Fx)_-\|_{\ell^2}\le4\eta_J\). Taking the positive part of the first summand as in that lemma completes the proof.
\end{proof}

\subsection{Transfer operators and their averages}\label{b:transfers}

Fix \(n\ge2\) and set \(\varepsilon_n=2^{-4n}\). There will be \(n\) stages with common parameters \(L,N\) and individual parameters \(J_j\), all depending on \(n\). Write \(K_j=2K_{J_j,L}\) and \(\eta_j=\eta_{J_j}\). Choose the parameters in the following order.
\begin{enumerate}
\item Choose \(L\) so that \(L^{-1/p}\le\varepsilon_n\).
\item Fix \(J_n\ge J_0(p)\). Successively for \(i=n-1,\ldots,1\), choose \(J_i\ge J_0(p)\) so large that \(\eta_i\max_{j>i}K_j\le\varepsilon_n\).
\item Choose \(N>n\) so large that \(N^{1/2-1/p}\max_j K_j\le\varepsilon_n\).
\end{enumerate}
The last choice is possible since \(1/2-1/p<0\) and none of the preceding bounds depends on \(N\). We may now apply Lemma~\ref{lem:matrix} at each stage. Let \(\N_{n,j}=M_{d_{n,j}}\) with normalized trace \(\tau_{n,j}\), where \(d_{n,j}\) is a power of two chosen by that lemma. Denote the corresponding maps on \(E_j=L^p(\N_{n,j},\tau_{n,j})\) by \(D_j,F_j\). We suppress \(n\) in the notation for these spaces and maps.

For every coordinate permutation \(\Pi\) and \(i<j\), we have
\begin{equation}\label{b:pair}
 \|D_j\Pi F_i\|_{E_i\to E_j}\le C_p,\qquad
 D_j\Pi F_i x\ge-C_p\varepsilon_n\|x\|_p\one\quad(x\ge0).
\end{equation}
Indeed, by Lemma~\ref{lem:matrix} we may apply \eqref{b:matrixbounds} to the decomposition \(F_i x=a+b\) of Lemma~\ref{b:coeff} for a unit input, using the \(\ell^p\) estimate for \(a\) and the \(\ell^2\) estimate for \(b\). For positive \(x\) in the unit ball, Lemma~\ref{b:positive} bounds \(D_j\Pi a\) below by \(-C_pL^{-1/p}\one\), and \(D_j\Pi b\) is self-adjoint with operator norm at most \(C_pK_j\eta_i\).

Let \(\Pi_m e_l=e_{l+m}\), with indices taken modulo \(N\), and put
\[
 B_j(s)=D_{j+1}\Pi_{\lfloor Ns\rfloor}F_j
 \qquad(0\le s<1,\ 1\le j<n).
\]
Since \(F_jD_j=\id_{\C^N}\), we have, for \(1\le i<i+k\le n\),
\begin{equation}\label{b:prod}
 B_{i+k-1}(s_k)\cdots B_i(s_1)
 =D_{i+k}\Pi_{\sum_{\ell=1}^k\lfloor Ns_\ell\rfloor}F_i .
\end{equation}
Thus \eqref{b:pair} controls the entire product with a constant independent of its length. This identity avoids applying a lower bound for positive inputs to intermediate vectors of unknown sign.

We shall also need a stronger norm bound for each averaged operator. For \(\Rea\lambda\ge-d_0\) with \(d_0\ge0\), let
\[
 Q_\lambda=\int_0^1e^{-\lambda s}\Pi_{\lfloor Ns\rfloor}\,ds .
\]
Each of the \(N\) coefficients of this cyclic convolution has modulus at most \(e^{d_0}/N\). Thus \(\|Q_\lambda\|_{\ell^2\to\ell^2}\le e^{d_0}\), and the Euclidean norm of each column is at most \(e^{d_0}/\sqrt N\). Using \(\|a\|_{\ell^1}\le N^{1-1/p}\|a\|_{\ell^p}\) gives
\[
 \|Q_\lambda\|_{\ell^p\to\ell^2}\le e^{d_0}N^{1/2-1/p}.
\]
Applying these two bounds to the decomposition of \(F_j x\) in Lemma~\ref{lem:matrix} and using \eqref{b:matrixbounds} yields
\begin{equation}\label{b:mean}
 \begin{aligned}
 \left\|2\int_0^1 e^{-\lambda s} B_j(s)\,ds\right\|_{E_j\to E_{j+1}}
 &=\|2D_{j+1}Q_\lambda F_j\|\\
 &\le C_p e^{d_0}K_{j+1}(N^{1/2-1/p}+\eta_j)\\
 &\le C_p' e^{d_0}\varepsilon_n .
 \end{aligned}
\end{equation}

\subsection{Transport along a chain}\label{b:transport}

On \(X_n=(\bigoplus_{j=1}^n L^p(0,1;E_j))_{\ell^p}\), define \(S_n(t)x=f(t,\cdot)\) recursively in the stage index \(j\) by
\begin{equation}\label{b:char}
 \begin{aligned}
 f_j(t,a)&=
 \begin{cases}
 x_j(a-t),&t<a,\\
 b_j(t-a),&t\ge a,
 \end{cases}\\
 b_1&=0,\qquad b_{j+1}(u)=2\int_0^1 B_j(s) f_j(u,s)\,ds
 \quad(1\le j<n).
 \end{aligned}
\end{equation}
The variable \(a\in(0,1)\) is position. The first stage is right translation with zero inflow. If \(f_j\) is continuous in time with values in \(L^p(0,1;E_j)\), then \(b_{j+1}\) is continuous by \eqref{b:pair} and H\"older's inequality. For the next stage one translates the locally \(L^p\) function equal to \(x_{j+1}(r)\) for \(0<r<1\) and \(b_{j+1}(-r)\) for \(r\le0\). This gives continuity at each stage. These same estimates give bounded dependence on \(x\) on compact time intervals for fixed \(n\). Restarting the recursion at any time gives the same solution, by the translation formula and induction on \(j\). Thus \(S_n\) is a \(C_0\)-semigroup. By induction \(f_j(t,\cdot)=0\) for \(t\ge j\), so \(S_n(t)=0\) for \(t\ge n\).

For \(k\ge1\) the contribution of \(x_i\) to \(f_{i+k}(t,a)\) is
\begin{equation}\label{b:path}
 2^k\int_{[0,1]^k}\one_{\{0\le u<s_1\}}
 D_{i+k}\Pi_{\sum_{\ell=1}^k\lfloor Ns_\ell\rfloor}
 F_i x_i(s_1-u)\,d\mathbf s,\qquad
 u=t-a-\sum_{\ell=2}^k s_\ell .
\end{equation}
We evaluate \(x_i\) only on the indicated region and set the integrand equal to zero elsewhere. For \(k=1\) the empty sum is zero. Formula \eqref{b:path} follows by successive substitution in \eqref{b:char} and \eqref{b:prod}. The condition \(u\ge0\) ensures that every intermediate boundary time is nonnegative. The inequality \(u<s_1\) selects the initial datum at stage \(i\). For \(k=0\) the contribution is simply translation with zero inflow.

For \(t\ge1\), every remaining term contains at least one transfer. Since \(F_i\one=0\) and \(\tau_{n,j}(D_j c)=0\) for every coefficient vector \(c\), it follows that
\begin{equation}\label{b:trace}
 S_n(t)\one=0,\qquad
 \tau_{n,j}\big((S_n(t)x)_j(a)\big)=0
 \quad\text{for a.e. }a\in(0,1).
\end{equation}

\subsection{Critical growth for a single positive initial vector}\label{b:bounds}

Let \(w_n=2^{-n}/n\) and define \(X=(\bigoplus_{n\ge2}X_n)_{\ell^p(w)}\) by
\[
 \|x\|_X^p=\sum_{n\ge2}w_n\|x^{(n)}\|_{X_n}^p .
\]

Write \(S(t)=\bigoplus_{n\ge2}S_n(t)\). We prove boundedness at the critical exponential rate and find a fixed positive vector attaining that rate in the logarithmic sense.

\begin{proposition}\label{b:growth}
The operators \(S(t)\) form a \(C_0\)-semigroup on \(X\) with
\[
 e^{\gamma t}\le\|S(t)\|\le C_p e^{\gamma t}\qquad(t\ge0).
\]
The rescaled semigroup \(e^{-\gamma t}S(t)\) converges strongly to zero, and there is \(x\in X_+\) such that
\begin{equation}\label{b:lowerorbit}
 \|S(t)x\|_X\ge c_p(1+t)^{-3-1/q}e^{\gamma t}\qquad(t\ge1)
\end{equation}
for some \(c_p>0\).
\end{proposition}

\begin{proof}
\emph{Upper bound.}
For \(b\ge0\) set \(\dvol_0(b)=0\) and, for \(m\ge1\), let
\[
 \dvol_m(b)=\sum_{\ell=0}^{m-1}2^\ell
 \int_{[0,1]^\ell}\one_{\{b-1<s_1+\cdots+s_\ell\le b\}}\,d\mathbf s .
\]
The summand for \(\ell=0\) is \(\one_{[0,1)}(b)\). If \(0\le b<1\), the simplex volume gives \(\dvol_m(b)\le\sum_{\ell\ge0}(2b)^\ell/\ell!\le e^2\). If \(b\ge1\), integration in the first variable gives
\[
 \dvol_m(b)=2\int_0^1\dvol_{m-1}(b-s)\,ds.
\]
Induction on \(m\) and \(2\int_0^1 e^{-\gamma s}\,ds=1\) yield \(\dvol_m(b)\le e^2 e^{\gamma b}\) for every \(b\ge0\).

In a single block \(n\), fix \(t\ge0\) and \(a\in(0,1)\) with \(a\le t\). Put \(b=t-a\). In \eqref{b:path} the variable \(u\) is independent of \(s_1\). Integrating first in \(s_1\) and using \eqref{b:pair} bounds the norm of the contribution from \(x_i\) to \(f_{i+k}(t,a)\) by
\[
 C_p\,2^k\|x_i\|_{L^p(0,1;E_i)}
 \int_{[0,1]^{k-1}}\one_{\{b-1<s_2+\cdots+s_k\le b\}}\,ds_2\cdots ds_k .
\]
Indeed \(0\le u<s_1\le1\), and \(\int_u^1\|x_i(s_1-u)\|_p\,ds_1\le\|x_i\|_{L^p(0,1;E_i)}\). For fixed \(k\) the output stages are distinct. Taking their \(\ell^p\)-norm and then summing in \(k\) gives
\[
 \left(\sum_{j=1}^n\|f_j(t,a)\|_p^p\right)^{1/p}
 \le 2C_p\dvol_{n-1}(t-a)\|x^{(n)}\|_{X_n}.
\]
For \(a>t\) only the initial translation occurs, with \(L^p\)-norm at most \(\|x^{(n)}\|_{X_n}\) on this part of the interval. Integration in \(a\) gives the uniform bound \(\|S_n(t)\|\le C_p e^{\gamma t}\). The weighted sum is therefore bounded at the same rate. It is strongly continuous by density of vectors supported on finitely many blocks. On these vectors \(S(t)\) eventually vanishes. The uniform rescaled bound gives strong convergence of \(e^{-\gamma t}S(t)\) to zero on \(X\).

\emph{A single positive input.}
In each block use the positive matrices \(Z_l\) of the first stage from Lemma~\ref{lem:matrix}. They satisfy \(\|Z_l\|_p=1\) and \(F_1 Z_l=e_l\), since \(F_1\one=0\) and \(F_1D_1=\id\). Take
\[
 x^{(n)}_1(r)=w_n^{-1/p}n^{-2}Z_{\lfloor-Nr\rfloor}\quad(0<r<1),
 \qquad x^{(n)}_j=0\quad(2\le j\le n).
\]
Here \(N\) and the matrices depend on \(n\). Then \(x\ge0\) and
\(\|x\|_X^p=\sum_{n\ge2}n^{-2p}<\infty\).

Fix \(t\ge1\) and \(a\in(0,1)\). For \(k=n-1\), set \(r=s_1-u\) in \eqref{b:path}. The last stage in block \(n\) is \(w_n^{-1/p}n^{-2}D_n c(t,a)\), where the coordinates of \(c(t,a)\) are nonnegative and sum to
\[
 H_k(t,a)=2^k\int_{[0,1]^k}\one_{\{0\le u<s_1\}}\,d\mathbf s .
\]
Before reduction modulo \(N\), the possible indices are
\(\lfloor-Nr\rfloor+\sum_{\ell=1}^k\lfloor Ns_\ell\rfloor\).
Since \(\sum_{\ell=1}^k s_\ell-r=t-a\), these integers lie between
\(\lfloor N(t-a)\rfloor-k\) and \(\lfloor N(t-a)\rfloor\). This follows by summing the \(k+1\) fractional parts, each in \([0,1)\). At most \(k+1\) coordinates occur. Testing against a dual column from Lemma~\ref{lem:matrix} gives
\[
 \|D_n c(t,a)\|_p\ge \tfrac14\max_l c_l(t,a)
 \ge \frac{H_k(t,a)}{4(k+1)} .
\]
The factor \(w_n^{1/p}\) in the ambient norm cancels the factor \(w_n^{-1/p}\) in the input. Since \(n=k+1\), the last stage contributes at least \(H_k(t,a)/(4(k+1)^3)\) to the weighted norm at \(a\).

\emph{Summing the last stages.}
Let \(\xi_1,\xi_2,\ldots\) be independent random variables with probability density \(2e^{-\gamma s}\) on \([0,1]\). Put \(\Xi_0=0\) and \(\Xi_k=\xi_1+\cdots+\xi_k\). Write \(b=t-a\) and order the integration variables as \(s_2,\ldots,s_k,s_1\). The condition \(0\le u<s_1\) becomes
\(\sum_{\ell=2}^k s_\ell\le b<\sum_{\ell=1}^k s_\ell\). Changing the measure gives
\[
 H_k(t,a)=\mathbb E\big[e^{\gamma\Xi_k}\one_{\{\Xi_{k-1}\le b<\Xi_k\}}\big].
\]
Let \(\theta=\mathbb E e^{-\xi_1}<1\) and \(m=\lceil(t+\log 2)/(-\log\theta)\rceil\).
Uniformly in \(a\), Markov's inequality gives
\(\mathbb P(\Xi_m\le b)\le e^b\theta^m\le1/2\).
The first \(m\) crossing events are disjoint and their union is \(\{\Xi_m>b\}\). Hence \(\sum_{k=1}^m H_k(t,a)\ge e^{\gamma(t-1)}/2\).
By H\"older's inequality,
\[
 \left(\sum_{k=1}^m\left[\frac{H_k(t,a)}{4(k+1)^3}\right]^p\right)^{1/p}
 \ge\frac{\sum_{k=1}^m H_k(t,a)}{4(m+1)^3m^{1/q}}
 \ge\frac{e^{\gamma(t-1)}}{8(m+1)^3m^{1/q}} .
\]
Taking the \(L^p\)-norm in \(a\) proves \eqref{b:lowerorbit}, since \(m=O(1+t)\). Together with the upper bound this yields \(\omega_0(S)=\gamma\).

Finally, let \(V\) be a \(C_0\)-semigroup with finite growth bound and fix \(s>0\). Write \(t=ls+r\) with \(l\) a nonnegative integer and \(0\le r<s\). Since \(\|V(t)\|\le\|V(s)\|^l\sup_{0\le v\le s}\|V(v)\|\), we obtain
\begin{equation}\label{b:submult}
 \omega_0(V)\le s^{-1}\log\|V(s)\|.
\end{equation}
Apply this to \(S\) to obtain the lower norm bound at every positive time.
\end{proof}

\subsection{The resolvent of the direct sum}

\begin{proposition}\label{b:empty}
Let \(G_n\) and \(G\) be the generators of \(S_n\) and \(S\). For each \(d_0\ge0\),
\[
 \sup_{n\ge2,\ \Rea\lambda\ge-d_0}\|R(\lambda,G_n)\|<\infty.
\]
In particular, \(\sigma(G)=\varnothing\).
\end{proposition}
\begin{proof}
Since \(S_n(n)=0\), the finite-time Laplace integral satisfies
\[
 R(\lambda,G_n)x=\int_0^n e^{-\lambda t}S_n(t)x\,dt
 \qquad(\lambda\in\C).
\]
Indeed write \(B_\lambda\) for the integral operator. For \(x\in D(G_n)\), differentiation of \(e^{-\lambda t}S_n(t)x\) and integration give \((\lambda-G_n)B_\lambda x=B_\lambda(\lambda-G_n)x=x\). Density of \(D(G_n)\) and closedness of \(G_n\) extend the first identity to every \(x\in X_n\).

Fix \(\Rea\lambda\ge-d_0\), put \(y=R(\lambda,G_n)x\), and let \(h_j\) be the Laplace transform of the boundary input \(b_j\) at \(\lambda\). These inputs have compact time support in each chain. By \eqref{b:char} and Fubini's theorem,
\begin{align*}
 y_j(a)&=V_\lambda x_j(a)+e^{-\lambda a}h_j,\qquad
 V_\lambda x_j(a)=\int_0^a e^{-\lambda(a-r)}x_j(r)\,dr,\\
 h_1&=0,\qquad h_{j+1}=2\int_0^1 B_j(s)y_j(s)\,ds .
\end{align*}
Using \(\|V_\lambda\|\le e^{d_0}\) and \eqref{b:pair} on the first term, and \eqref{b:mean} on the second, yields
\[
 \|h_{j+1}\|_p\le C_p e^{d_0}\|x_j\|_{L^p(0,1;E_j)}
 + C_p'e^{d_0}\varepsilon_n \|h_j\|_p .
\]
Set \(\|h\|_{\ell^p}=(\sum_{j=1}^n\|h_j\|_p^p)^{1/p}\). Since \(h_1=0\), summing over the stages gives
\begin{align*}
 \|h\|_{\ell^p}&\le C_p e^{d_0}\|x\|_{X_n}
             +C_p'e^{d_0}\varepsilon_n\|h\|_{\ell^p},\\
 \|y\|_{X_n}&\le e^{d_0}\big(\|x\|_{X_n}+\|h\|_{\ell^p}\big).
\end{align*}
For fixed \(d_0\) the coefficient \(C_p'e^{d_0}\varepsilon_n\) is at most \(1/2\) for all sufficiently large \(n\). Absorbing this term yields
\(\|y\|_{X_n}\le C_{p,d_0}\|x\|_{X_n}\), uniformly in \(\operatorname{Im}\lambda\). The finitely many remaining chains are covered by the finite-time integral.

For each \(\lambda\in\C\) the direct sum of the resolvents is therefore bounded. Writing \(R_\lambda\) for this direct sum, we have \((\lambda-G)R_\lambda x=x\) for every \(x\) with finitely many nonzero blocks. For the block truncations \(x^{[N]}\to x\), we have \(R_\lambda x^{[N]}\to R_\lambda x\) and \(GR_\lambda x^{[N]}\to\lambda R_\lambda x-x\). Approximation by such vectors and closedness of \(G\) give surjectivity. Injectivity follows by projection onto each block, since the coordinate projections commute with the semigroup.
\end{proof}

\subsection{Individual eventual positivity}\label{b:positiveend}

The transport space is itself a tracial \(L^p\)-space. More precisely, let
\[
 \mathcal B=\prod_{n\ge2}\prod_{j=1}^n
 \big(L^\infty(0,1)\,\overline\otimes\,\N_{n,j}\big),\qquad
 \phi(x)=\sum_{n\ge2}w_n\sum_{j=1}^n
 \int_0^1\tau_{n,j}(x_j^{(n)}(a))\,da .
\]
The product denotes the von Neumann algebra of bounded families. Its faithful normal trace satisfies \(\phi(\one)=\sum_{n\ge2}nw_n=1/2\). The canonical identification \(X=L^p(\mathcal B,\phi)\) follows by computing norms on simple functions in finitely many components and passing to the completion.

\begin{proof}[Proof of Theorem~\ref{b:example}]
Let \(x\in X_+\) and \(t\ge1\). Apply the order estimate in \eqref{b:pair} directly to \eqref{b:path}. Integrate in \(s_1\) as in Proposition~\ref{b:growth}. The remaining domain of integration has volume at most one. Thus at each stage of block \(n\) we obtain the lower bound
\[
 -C_p\varepsilon_n\sum_{k=1}^{n-1}2^k\|x^{(n)}\|_{X_n}\one
 \ \ge\ -C_p2^n\varepsilon_n w_n^{-1/p}\|x\|_X\one.
\]
Blocks with \(n\le t\) have vanished. Hence, with \(u=\one_{\mathcal B}\),
\begin{equation}\label{b:error}
 S(t)x\ge-\delta(t)\|x\|_X u,\qquad
 \delta(t)=C_p\sup_{n>t} 2^{-3n}(n2^n)^{1/p}\longrightarrow0 .
\end{equation}
We also have \(S(t)u=0\) and \(\phi S(t)=0\) for \(t\ge1\) by \eqref{b:trace}.

Take \(\A=\C\oplus\mathcal B\) with faithful normal tracial state
\[
 \tau(a,x)=\frac{a+\phi(x)}{1+\phi(u)}.
\]
Set \(e=(1,u)=\one_\A\) and \(Jy=(-\phi(y),y)\). Every \(f=(a,x)\in L^p(\A,\tau)\) has the unique representation
\[
 f=b e+Jy,\qquad b=\tau(f),\quad y=x-bu .
\]
This change of coordinates and its inverse are bounded, since \(\phi\) is bounded on \(X\). Define
\[
 T(t)(b e+Jy)=b e+JS(t)y .
\]
This gives a real \(C_0\)-semigroup similar to \(\id_\C\oplus S(t)\). Indeed, translations, coefficient maps, permutations and synthesis preserve self-adjointness or the corresponding real subspaces. The formula gives \(T(t)e=e\) and \(\tau T(t)=\tau\) at every time.

\emph{Spectrum and resolvent bounds.}
The generator is similar to \(0\oplus G\). By Proposition~\ref{b:empty} its resolvent in these coordinates is
\(\lambda^{-1}\id_\C\oplus R(\lambda,G)\) with the second summand entire. This proves the assertion about the spectrum, pole and projection. The same proposition gives \(\sup_{\Rea\lambda\ge0}\|R(\lambda,G)\|<\infty\). This controls \((\Rea\lambda)\|R(\lambda,G)\|\) for \(0<\Rea\lambda\le2\gamma\). If \(\Rea\lambda>2\gamma\), Proposition~\ref{b:growth} and the Laplace integral give
\[
 (\Rea\lambda)\|R(\lambda,G)\|
 \le C_p\,\frac{\Rea\lambda}{\Rea\lambda-\gamma}\le2C_p .
\]
The scalar summand satisfies \((\Rea\lambda)/|\lambda|\le1\). Similarity therefore gives the Kreiss condition.

\emph{Growth and positivity.}
Proposition~\ref{b:growth} and similarity give the upper bound in (iii), \(\omega_0(T)=\gamma\) and strong convergence after rescaling. The lower bound follows from \eqref{b:submult}. For \(t\ge1\), the identities \(S(t)u=0\) and \(\phi S(t)=0\) give
\begin{equation}\label{b:tailidentity}
 T(t)(a,x)=(b,bu+S(t)x),\qquad (T(t)-P)(a,x)=(0,S(t)x).
\end{equation}
If \(0\ne f=(a,x)\ge0\), then \(x\ge0\) and \(b>0\) by faithfulness. Choose \(t_f\ge1\) so that \(\delta(t)\|x\|_X\le b/2\) for \(t\ge t_f\). Now \eqref{b:error} gives \(T(t)f\ge b e/2\).

Suppose \(T(s)\) were positive at some \(s>0\). Every \(T(ms)\), \(m\ge1\) an integer, would be positive, unital and trace preserving. On bounded self-adjoint elements these operators would be contractions in \(L^\infty\) by order and in \(L^1\) by decomposition into positive and negative parts. Separating real and imaginary parts gives a bound of two on both spaces for arbitrary bounded inputs. Extension by density in \(L^1\) and complex interpolation \cite{px} give \(\|T(ms)\|_{p\to p}\le2\), since the interpolated maps agree with \(T(ms)\) on the dense subspace \(\A\) of \(L^p(\A,\tau)\). This contradicts \(e^{\gamma ms}\le\|T(ms)\|\).

\emph{Convergence and growth of the same orbit.}
For \(t\ge1\) and \(x\ge0\), put \(h=S(t)x\). Since \(\phi(h)=0\), inequality \eqref{b:error} gives
\[
 \|h\|_{L^1(\mathcal B,\phi)}=2\phi(h_-)
 \le2\phi(u)\delta(t)\|x\|_X .
\]
If \(0\le x\le u\), apply \eqref{b:error} to \(x\) and to \(u-x\). Since \(S(t)u=0\), this yields
\(-\delta(t)\|u\|_Xu\le h\le \delta(t)\|u\|_Xu\).
Thus \(\|S(t)x\|_\infty\le\delta(t)\|u\|_X\) on that interval of inputs. Decomposition into four positive parts and \eqref{b:tailidentity} give both bounds in \eqref{b:rates}, since
\[
 \delta(t)\le C_p(1+t)^{1/p}2^{-(3-1/p)t}.
\]
Here one can bound the supremum in \eqref{b:error} by writing \(n=t+r\) and using boundedness of \((1+r)^{1/p}2^{-(3-1/p)r}\) for \(r\ge0\). The restriction to \(L^\infty\) in \eqref{b:rates} is asserted only for \(t\ge1\).

Finally choose \(x\) from \eqref{b:lowerorbit} and put \(f_0=(0,x)\). For \(t\ge1\),
\[
 \|T(t)f_0\|_p\ge (2/3)^{1/p}\|S(t)x\|_X-\|Pf_0\|_p .
\]
The factor is the trace normalization \(1/(1+\phi(u))\) raised to \(1/p\). The lower estimate \eqref{b:lowerorbit} and (iii) give the first limit in \eqref{b:single} for \(f_0\). The second follows from \eqref{b:rates}. By (ii) choose \(s_0\ge1\) such that \(T(s)f_0\ge\tau(f_0)\one/2\) for all \(s\ge s_0\). Then
\[
 f=\tau(f_0)^{-1}T(s_0)f_0
\]
has trace one and \(T(t)f\ge\one/2\) for all \(t\ge0\). Both limits persist under this fixed time shift and normalization, since \(T(t)f=T(t+s_0)f_0/\tau(f_0)\) and \((t+s_0)/t\to1\).
\end{proof}

\section{Counterexamples on the hyperfinite factor}\label{sec:factor}

The type~I algebra in Theorem~\ref{b:example} depends on the construction. We now pass to one fixed factor. The main issue is to extend a semigroup from a complemented subspace while preserving strong continuity at zero and the spectrum of the generator.

\begin{theorem}\label{th:factor}
For each \(1<p<2\), all conclusions \textup{(i)}--\textup{(iv)} of Theorem~\ref{b:example} hold with \(\A\) replaced by the hyperfinite factor \(\HF\) of type \(\mathrm{II}_1\) with its normalized trace.
\end{theorem}

\begin{proof}
\emph{The embedding.}
Use the same symbol \(\tau\) for the normalized traces. The algebra to be embedded is
\[
 \A=\C\oplus\prod_{n\ge2}\prod_{j=1}^n
 \big(L^\infty(0,1)\,\overline\otimes\, M_{d_{n,j}}\big).
\]
The scalar summand has trace \(2/3\) and each stage \((n,j)\) has trace \(\mu_n=2w_n/3\). Split the tensor coordinates of \(\HF\) into two infinite sets to write \(\HF=\HF_1\overline\otimes\HF_2\), with both factors isomorphic to \(\HF\). The tensor diagonal in \(\HF_1\) identifies with \(L^\infty(0,1)\) by binary expansion. Put
\[
 e_0=\one_{[0,2/3)}\otimes\one,\qquad e=\one_{[0,1/2)}\otimes\one\le e_0 .
\]
Partition \([2/3,1)\) into intervals \(I_{n,j}\) of lengths \(\mu_n\), possible since \(\sum_{n\ge2}n\mu_n=1/3\). Denote the corresponding projections by \(e_{n,j}\). Map the scalar summand onto \(\C e_0\). On each \(I_{n,j}\) rescale the position variable affinely to \((0,1)\) and use the first \(\log_2 d_{n,j}\) coordinates of \(\HF_2\) for the matrix part. Lemma~\ref{lem:matrix} makes this number an integer. The disjoint supports give a normal unital trace-preserving embedding of \(\A\) into \(\HF\).

Identify \(\A\) with its image and let \(\Ex\) be the trace-preserving conditional expectation onto \(\A\). We use its positive contractive extensions to the tracial spaces \cite[Section~7]{px}. On \(e_0L^p(\HF)e_0\) we have
\[
 \Ex x=\frac{\tau(x)}{\tau(e_0)}e_0 ,
\]
by bimodularity, the form of the scalar summand and trace preservation.

\emph{The complement as a real space.}
Consider the real Banach spaces
\[
 Y=(\ker\Ex)_{\sa},\qquad Z=L^p(0,1;L^p(\HF)_{\sa}),
\]
where the subscript denotes the self-adjoint part with real scalars. We prove \(Y\simeq Z\) by Pe\l czy\'nski's decomposition method \cite[Theorem~2.2.3(b)]{ak}. First, constant functions embed \(Y\) complementably into \(Z\), with retraction
\[
 g\longmapsto (I-\Ex)\int_0^1g(s)\,ds .
\]

For the reverse embedding, \(e\) selects one diagonal entry of the first tensor coordinate of \(\HF_1\). Regrouping the remaining coordinates gives, with normalized corner trace,
\[
 e\HF e\simeq M_2\overline\otimes\HF\overline\otimes\HF .
\]
Let \(\mathcal D\simeq L^\infty(0,1)\) be the tensor diagonal in the middle factor. Identify \(Z\) with \(L^p(\mathcal D\overline\otimes\HF)_{\sa}\) by first identifying simple functions and then completing. Send \(h\in Z\) to
\[
 J_0h=\begin{pmatrix}0&h\\h&0\end{pmatrix}
\]
in this corner, extended by zero on \(1-e\). Since the image has trace zero and is supported in \(e_0\), it belongs to \(Y\). The absolute value has two diagonal entries equal to \(|h|\), so \(\|J_0h\|_p=2^{-1/p}\|h\|_Z\) in the ambient trace. A bounded real left inverse is obtained by compressing to \(e\), taking the self-adjoint part of the \((1,2)\) entry and applying the trace-preserving expectation onto \(\mathcal D\overline\otimes\HF\).

Consequently \(Y\simeq Z\oplus B\) for some complemented subspace \(B\) of \(Y\). By the first embedding \(B\) is also complemented in \(Z\), say \(Z\simeq B\oplus C\). Partitioning \((0,1)\) into countably many intervals and rescaling gives \(Z\simeq\ell^p(Z)\). Hence
\[
 Z\simeq\ell^p(B)\oplus\ell^p(C)\simeq B\oplus Z\simeq Y ,
\]
where the middle isomorphism separates the first copy of \(B\). Given a real isomorphism \(U:Y\to Z\), define
\[
 U_{\C}x=U\big((x+x^*)/2\big)+\ii U\big((x-x^*)/(2\ii)\big).
\]
This gives a complex-linear isomorphism from \(\ker\Ex\) onto \(L^p(0,1;L^p(\HF))\) preserving the involution. Indeed both self-adjoint parts have norm at most \(\|x\|_p\), and the same construction with \(U^{-1}\) gives a bounded inverse. The embeddings and retractions above are bounded in terms of \(p\) alone, and the regrouping uses \(\ell^p\)-sums. Thus we may take \(\|U_{\C}\|\|U_{\C}^{-1}\|\le C_p\).

\emph{The extension.}
On the Bochner space take the right shift \(g(r)\mapsto\one_{\{r>t\}}g(r-t)\), with \(g\) extended by zero. This is a strongly continuous semigroup, as follows by density of continuous functions with compact support. Transfer it by \(U_{\C}\) to a real semigroup \(V\) on \(\ker\Ex\). It is uniformly bounded, say by \(C\), and vanishes for \(t\ge1\). Its generator \(H\) has empty spectrum. Indeed the finite-time Laplace identity gives
\[
 R(\lambda,H)=\int_0^1e^{-\lambda s}V(s)\,ds\quad(\lambda\in\C),
 \qquad \|R(\lambda,H)\|\le C/(\Rea\lambda)\quad(\Rea\lambda>0).
\]
For the semigroup \(T\) of Theorem~\ref{b:example} set
\[
 \widetilde T(t)=T(t)\Ex+V(t)(I-\Ex).
\]
This is a real \(C_0\)-semigroup on the direct sum \(L^p(\A)\oplus\ker\Ex=L^p(\HF)\). It fixes the identity and preserves the trace, since \(\ker\Ex\) consists of trace-zero vectors. For its generator \(\widetilde A\) we have
\[
 R(\lambda,\widetilde A)=R(\lambda,A)\Ex+R(\lambda,H)(I-\Ex)
 \qquad(\lambda\ne0).
\]
The second term is entire. This proves the Kreiss bound and shows that the spectrum is \(\{0\}\), with a simple pole and residue \(P_{\HF}=P\Ex=\tau(\cdot)\one\).

For \(t\ge1\) we have \(\widetilde T(t)=T(t)\Ex\). If \(0\ne f\ge0\), then \(\Ex f\ge0\) and \(\tau(\Ex f)=\tau(f)>0\), so the eventual lower bound follows from the one on \(\A\). Restriction to \(L^p(\A)\) excludes positivity at every positive time and gives the lower norm bound as well as the orbit in \eqref{b:single}. The upper bound and strong convergence after rescaling follow from the direct sum formula. Finally,
\[
 \widetilde T(t)-P_{\HF}=(T(t)-P)\Ex\qquad(t\ge1),
\]
so contractivity of \(\Ex\) on \(L^p\) and \(L^\infty\) gives \eqref{b:rates}.
\end{proof}

\subsection{Failure of the convolution estimate below two}\label{b:contrast}
The first transfer in each chain shows why Theorem~\ref{th:conv} cannot extend to \(1<p<2\). No modulus tending to zero with \(\varepsilon\) is possible, even when we integrate the norm of the order error.

\begin{proposition}\label{pr:failure}
Let \(1<p<2\) and \(E=L^p(\HF)\). There are norm-continuous kernels \(K^{(n)}:[-1,1]\to\mathcal L(E)\) of real contractions and vectors \(D^{(n)}\in E_+\) such that
\begin{gather*}
 K^{(n)}_r z\ge-\|z\|_pD^{(n)}\quad(z\ge0,\ -1\le r\le1),\\
 \left\|\int_{-1}^1 K^{(n)}_r\,dr\right\|+2\|D^{(n)}\|_p\longrightarrow0 ,
 \qquad
 \liminf_{n\to\infty}\|\mathcal K^{(n)}\|_{L^\infty(I;E)\to\LP^p}>0 .
\end{gather*}
Here \(2\|D^{(n)}\|_p=\int_{-1}^1\|D^{(n)}\|_p\,dr\), since the error vector is independent of \(r\). The same lower bound holds for the norms from \(\LP^p\) to \(\LP^p\).
\end{proposition}

\begin{proof}
First use the step kernel \(B_1(r)\) of block \(n\), extended by zero outside \([0,1)\). Given \(z\in E\), average the first stage of \(\Ex z\) over position in \((0,1)\), apply \(B_1(r)\) and place the result in the second stage as a constant function, with all other components zero. Call this operator \(L_r^{(n)}\). The averaging map has norm at most \(\mu_n^{-1/p}\), and insertion multiplies the norm by \(\mu_n^{1/p}\). By \eqref{b:pair} and \eqref{b:mean},
\[
 \sup_r\|L_r^{(n)}\|\le C_p,\qquad
 \left\|\int_{-1}^1 L_r^{(n)}\,dr\right\|\le C_p\eps_n,\qquad
 L_r^{(n)}z\ge-C_p\eps_n\mu_n^{-1/p}\|z\|_p e_{n,2}\quad(z\ge0).
\]
The error vector has norm at most \(C_p\eps_n\).

For \(s\in I\), take the input \(\mu_n^{-1/p}D_1e_{\lfloor Ns\rfloor}\) in the first stage, independent of position, and zero elsewhere. Here the \(e_l\) are coordinate vectors with indices modulo \(N\). The input has norm at most \(2\) at every time, since \(\|Z_i\|_p=1\) and \(\|Y_i\|_p\le2\). At \(t\in I\) the convolution gives in the second stage
\[
 \mu_n^{-1/p}D_2\int_0^t
 e_{\lfloor N(t-s)\rfloor+\lfloor Ns\rfloor}\,ds ,
\]
since \(F_1D_1=\id\). The coefficients sum to \(t\) and occupy at most the two indices \(\lfloor Nt\rfloor\) and \(\lfloor Nt\rfloor-1\) modulo \(N\). One is at least \(t/2\). Testing against the corresponding \(W_i\) of norm at most \(4\) gives an \(E\)-norm at least \(t/8\). Thus the convolution norm is at least \(1/(16(p+1)^{1/p})\).

Replace the jumps, including the endpoint transitions, by affine interpolants on disjoint intervals of length at most \(N^{-2}\). Convex combinations preserve the order estimate and the uniform norm bound. The \(L^1\)-error in operator norm is \(O_p(N^{-1})\), which tends to zero and bounds the change in the convolution norm by Young's inequality. Divide the resulting kernels and error vectors by a common constant independent of \(n\) to obtain contractions. Finally \(L^\infty(I;E)\) embeds contractively into \(\LP^p\), since \(I\) has measure one.
\end{proof}

\section{Classification and the Abel bound}\label{sec:class}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Corollary~\ref{cor:above} gives \textup{(iii)}\(\Rightarrow\)\textup{(i)}. Since the normalized trace of \(\HF\) is finite, \textup{(i)} implies \textup{(ii)}. For every \(1<p<2\), Theorem~\ref{th:factor} gives an individually eventually positive semigroup on \(L^p(\HF)\) with \(s(A)=0<\gamma=\omega_0(T)\). This proves \textup{(ii)}\(\Rightarrow\)\textup{(iii)}.
\end{proof}

The adjoint semigroup of the example cannot be individually eventually positive. By reflexivity it is strongly continuous on \(L^q(\HF)\) with \(q=p/(p-1)>2\), and passage to the adjoint preserves both bounds. Corollary~\ref{cor:above} would therefore contradict the strict inequality. For fixed \(y\ge0\) the time after which \(\langle T(t)'y,x\rangle\ge0\) can depend on \(x\ge0\). This prevents the duality argument of Corollary~\ref{cor:uniform} from applying.

We next prove Theorem~\ref{th:kreiss}. The first step works for all finite exponents and adapts the interval comparison of \cite[Theorems~3.4 and~3.9]{clr}. We apply a resolvent to an integral of a single orbit that has already become positive. This gives a growth exponent in terms of \(K\) and \(p\) alone.

\begin{lemma}\label{lem:window}
Let \(1\le p<\infty\) and let \(T\) be an individually eventually positive \(C_0\)-semigroup on \(L^p(\M,\tau)\) that is Abel bounded with constant \(K\). Then, with \(\delta\) as in \eqref{eq:poly},
\begin{equation}\label{eq:window}
     \left\|\int_{t-2}^t T(s)\,ds\right\|=O_T(t^{1-\delta})
     \qquad(t\to\infty).
\end{equation}
\end{lemma}

\begin{proof}
By the Abel hypothesis, Lemma~\ref{lem:cone} applies to \(S=T\) with \(c=\lambda\) for every \(\lambda>0\).

Fix \(x\ge0\), choose \(m\) with \(T(s)x\ge0\) for \(s\ge m\), and take \(t>m+2\). Write
\[
 U_\ell=\int_0^\ell T(t-r)x\,dr\qquad (0<\ell\le t-m).
\]
For \(2\ell\le t-m\), let \(W=U_{2\ell}-U_\ell\). Since \(t-2\ell\ge m\), the semigroup law gives \(W\in\pc_T\). With \(\lambda=(\log 2)/\ell\), \eqref{eq:ordres} gives
\begin{align*}
 \lambda R(\lambda,A)W
 &\ge \int_\ell^{2\ell}\int_{r-\ell}^r
             \lambda e^{-\lambda v}T(t-r+v)x\,dv\,dr\\
 &=\left(e^{-\lambda\ell}-e^{-2\lambda\ell}\right)
            \int_0^\ell e^{\lambda u}T(t-u)x\,du
 \ \ge\ \tfrac14 U_\ell .
\end{align*}
Indeed, the integration region on the first line is contained in
\([\ell,2\ell]\times[0,2\ell]\), and the integrand is positive on the entire rectangle. The equality uses \(u=r-v\). Consequently \(\|W\|_p\ge(4K)^{-1}\|U_\ell\|_p\). For positive \(a,b\) one has
\(\|a+b\|_p^p\ge\|a\|_p^p+\|b\|_p^p\). Indeed let \(Z=[a^{1/2}\ b^{1/2}]\). With the unnormalized matrix trace, the compression of \(Z^*Z\) to its block diagonal is contractive in \(L^p\). This follows by averaging the identity and conjugation by \(\operatorname{diag}(1,-1)\). Therefore
\[
 (\|a\|_p^p+\|b\|_p^p)^{1/p}
 =\|\operatorname{diag}(a,b)\|_p
 \le\|Z^*Z\|_p=\|ZZ^*\|_p=\|a+b\|_p .
\] Thus
\[
       \|U_{2\ell}\|_p^p
       \ge\big(1+(4K)^{-p}\big)\|U_\ell\|_p^p
       =2^{p\delta}\|U_\ell\|_p^p .
\]
Choose the largest integer \(j\ge0\) with \(2^{j+1}\le t-m\). Apply \eqref{eq:ordres} to \(T(m)x\) with \(\lambda=1/(t-m)\). Positivity and the Abel bound yield
\[
 2^{j\delta}\|U_2\|_p
 \le\|U_{2^{j+1}}\|_p
 \le\|U_{t-m}\|_p
 \le eK(t-m)\|T(m)x\|_p .
\]
Since \(2^j>(t-m)/4\), the desired bound holds on each positive vector, with a constant depending on the vector. By local boundedness and decomposition into four positive parts, the family
\[
 \left\{t^{\delta-1}\int_{t-2}^t T(s)\,ds:t\ge 2\right\}
\]
is pointwise bounded on \(E\). Uniform boundedness gives \eqref{eq:window}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:kreiss}]
For \(p=1\) or \(2\le p<\infty\), combine Lemma~\ref{lem:window} with Proposition~\ref{pr:reduction}, using \(0<\delta<1\). For \(1<p<2\) the assertion follows from Theorem~\ref{th:factor}.
\end{proof}

\subsection{The commutative case}
In the remaining range of exponents the order structure of classical \(L^p\)-spaces allows a different argument. We combine Lemma~\ref{lem:window} with Arnold's domination argument \cite{arnold,arnoldgap} on a moving interval.

\begin{proposition}\label{pr:classical}
Let \(1<p<2\). If an individually eventually positive \(C_0\)-semigroup on a classical \(L^p\)-space is Abel bounded with constant \(K\), then \eqref{eq:poly} holds with the same exponent \(\delta\).
\end{proposition}
\begin{proof}
Let \(x\ge0\), take \(a\) with \(T(s)x\ge0\) for \(s\ge a\), and set
\[
 g=\left(\int_0^1 |T(a+r)x|^p\,dr\right)^{1/p},\qquad
 J\psi=\int_0^1\psi(r)T(a+r)x\,dr
 \quad\big(\psi\in L^q(0,1;\R)\big).
\]
Pointwise H\"older gives \(|J\psi|\le\|\psi\|_qg\). In the closed real unit ball \(B\) of \(L^q(0,1)\), the sets
\[
 \{\psi\in B:T(u)(g\pm J\psi)\ge0\ \text{for both signs and all }u\ge n\},
 \qquad n\ge1,
\]
are closed and cover \(B\). By Baire, one contains a ball \(\psi_0+cB\) with \(c>0\), since the open unit ball is dense in \(B\). Taking opposite signs at \(\psi_0+c\psi\) and \(\psi_0-c\psi\) yields
\[
                   |T(u)J\psi|\le c^{-1}T(u)g
                   \qquad(u\ge n,\ \psi\in B).
\]
For \(t\ge n+a+2\) take a real unit vector \(h\in L^q(t-1,t)\), extended by zero. Put \(\psi_u(r)=h(u+a+r)\), so \(\psi_u\in B\). Fubini and the semigroup law give
\[
 \left|\int_{t-1}^t h(v)T(v)x\,dv\right|
 =\left|\int_{t-a-2}^{t-a} T(u)J\psi_u\,du\right|
 \le c^{-1}\int_{t-a-2}^{t-a}T(u)g\,du .
\]
For each \(v\in[t-1,t]\), the substitution \(u=v-a-r\) includes the whole range \(0\le r\le1\). Take the pointwise supremum over a countable dense subset of the real unit sphere of \(L^q(t-1,t)\). By scalar duality this gives the time \(L^p\)-norm of \(T(\cdot)x\) pointwise. One can restrict to a \(\sigma\)-finite support by taking the union of the supports of a countable dense subset of the continuous orbit and of the majorant. Hence \eqref{eq:window} implies
\[
 \left(\int_{t-1}^t\|T(v)x\|_p^p\,dv\right)^{1/p}
 \le c^{-1}\left\|\int_{t-a-2}^{t-a}T(u)g\,du\right\|_p
 =O_x(t^{1-\delta}).
\]
Putting \(M=\sup_{0\le r\le1}\|T(r)\|\), we have \(\|T(t)x\|_p\le M\|T(v)x\|_p\) for \(t-1\le v\le t\). Raising to the power \(p\) and integrating proves the estimate on \(x\). Decomposition into positive parts and uniform boundedness finish the proof.
\end{proof}

\section*{Acknowledgements and funding}
Daniel Kmita was supported in part by a scholarship from the Coordena\c c\~ao de Aperfei\c coamento de Pessoal de N\'ivel Superior -- Brasil (CAPES). Carlos Lizama acknowledges support from the Agencia Nacional de Investigaci\'on y Desarrollo (ANID), Chile, through Fondo Nacional de Desarrollo Cient\'ifico y Tecnol\'ogico (FONDECYT) grant~1260057.

\section*{Declaration of competing interests}
The authors declare that they have no competing interests.

\section*{Data availability}
No datasets were generated or analysed in this study.

\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
The authors used ChatGPT 6.3 Astra (OpenAI) to search the literature, develop and check mathematical arguments, and draft and revise the manuscript. 
 After using this tool, the authors reviewed and edited the manuscript and verified the proofs and references.
The authors take full responsibility for the content of this article.

\begingroup\footnotesize\urlstyle{same}

\endgroup
\end{document}